\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1.0in,headheight=14pt,headsep=18pt,footskip=27pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathpazo,booktabs,graphicx,xcolor}
\usepackage[scaled=.92]{helvet}
\usepackage{microtype,fancyhdr,titlesec,enumitem}
\definecolor{ink}{HTML}{142F3B}
\definecolor{teal}{HTML}{086B71}
\definecolor{rust}{HTML}{A44024}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdftitle={The Mullet Transform},pdfsubject={Birational reconstruction from unordered critical points and signed walls},pdfauthor={Adam Guetz}}
\pdftrailerid{}
\renewcommand{\headrulewidth}{.3pt}
\titleformat{\section}{\sffamily\Large\bfseries\color{ink}}{\color{teal}\thesection}{.65em}{}
\titleformat{\subsection}{\sffamily\large\bfseries\color{teal}}{\thesubsection}{.55em}{}
\titlespacing*{\section}{0pt}{2.4ex}{1ex}
\titlespacing*{\subsection}{0pt}{1.9ex}{.6ex}
\setlist{nosep,leftmargin=1.55em}

\newcommand{\Gr}{\mathrm{Gr}}
\newcommand{\R}{\mathcal R}
\newcommand{\B}{\mathcal B}

\newcommand{\CC}{\mathbb C}

\newcommand{\dl}{\mathrm d\log}

\newcommand{\st}{\mathrm i}
\newcommand{\lab}[1]{\textcolor{teal}{\sffamily\bfseries #1}}
\newcommand{\lead}[1]{\par\medskip\noindent\lab{#1}\quad}
\newcommand{\notefig}[2]{\par\smallskip\noindent{\small\lab{Figure #1.} #2\par}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}

\newtheorem*{matching}{Matching lemma}
\date{21 December 2026}
\begin{document}
\fancypagestyle{titlepageinfo}{%
 \fancyhf{}\renewcommand{\headrulewidth}{0pt}%
 \fancyfoot[L]{\sffamily\footnotesize\color{teal}\textcopyright\ 2026 Adam Guetz\quad
 Text and figures \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\quad
 Software \href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}}%
 \fancyfoot[R]{\sffamily\footnotesize\color{teal}Proof candidate}}
\thispagestyle{titlepageinfo}
\noindent{\sffamily\small\bfseries\color{teal}LEARNED RESPONSE LABS\hfill PREPRINT\quad / \quad 21 December 2026}\par
\vspace{16pt}
\noindent{\fontsize{32}{36}\selectfont\sffamily\bfseries\color{ink}The Mullet Transform\par}
\smallskip
\noindent{\Large\color{ink}Birational reconstruction from unordered\\[2pt]critical points and signed walls\par}
\medskip
\noindent{\large Adam Guetz}\par
\vspace{9pt}\hrule height .5pt\vspace{10pt}
\noindent\lab{Abstract.}
Each of eight flags observes a plane in $\Gr(3,5)$ in two ways.
One records the critical points of a quintic. The other records six
signed walls and two logarithmic endpoints. Erase all labels and
change coordinates independently on the two observing lines.
Can we recover the six parameters of the plane and identify the flags?

For consecutive moment rows and for a general known frame,
104 of the 112 designs with distinct flags are generically birational
onto their images. This gives a correspondence between pairs of
critical sets and pairs of wall sets. The eight remaining designs have
a quartic inverse with group $S_4$. Fixing the other five recovered
parameters at general values, the Galois closure over the scale
line has genus 13.

A single critical set leaves sixty rational surfaces of possible planes.
We compute the permutation group of these surfaces. Its smallest
blocks let us replace 100,800 geometric assignments for two critical
sets by 84 rational incidence tests and a comparison of eight
quadratic extensions.
\par\medskip
\noindent\includegraphics[width=\linewidth]{placements.pdf}
\notefig{1}{The mixed inverse and the positive domain. A row records the source
flag and a column the wall flag. Dark squares keep one point free. Orange
squares have four solutions. On the right, each teal edge represents an
overlap of strict charts. The gray chords have algebraic meaning only.}

\medskip\noindent\textbf{Scope.}
Both observations concern one lower plane in $\Gr(3,5)$.
They need not arise at the same point of a higher-dimensional physical
space. The construction recovers a family of marked laws while leaving
the choice of a phase and of transport between flags to further data.

\newpage
\section{Two observations on different lines}\label{setup}
Why these two maps? A boundary calculation in positive geometry
measures one six-form by a quintic and by two ordered maps per mark
\cite{face}. We keep the critical points of the quintic and the poles
of the signed trace \cite{face,signed}. Equations~\eqref{chart}--\eqref{walls}
define the inverse problem independently of that interpretation.

Use $z_j=(1,j+1,(j+1)^2,(j+1)^3,(j+1)^4)$ for $j=0,\ldots,7$,
with cyclic indices. Section~\ref{frames} treats general known frames.
At start $i$ write $Z_a=z_{i+a-1}$ for $a=1,\ldots,8$.
A general $Y\in\Gr(3,5)$ has a unique presentation
\begin{equation}\label{chart}
 Y=\langle U,V,W\rangle,\quad
 \begin{aligned}
 U&=Z_1+q Z_2+h Z_3,\\
 V&=Z_1+T Z_6+d Z_7,\\
 W&=Z_1+e Z_7+f Z_8.
 \end{aligned}
\end{equation}
Intersection with each indicated three-span recovers one line.
Independence and nonzero normalizations hold on an open set by
Section~\ref{real}. We retain the external representatives.
All six coordinates depend on $i$.

\lead{Source observation.}
Use the determinant convention of \cite{face}.
\[
 [abc]=\det(V,W,Z_a,Z_b,Z_c),\qquad
 \langle abc\rangle=\det(U,W,Z_a,Z_b,Z_c).
\]
Define
\[
 \begin{array}{lll}
 N=[134],&D=[124],&E=N+q[234],\\
 L=\langle156\rangle,&G=\langle157\rangle,&R=L+d\langle756\rangle.
 \end{array}
\]
The first row depends linearly on $T$, the second on $h$.
Fix the five spectators $(q,d,e,f,F)$, where $F=hN^2/(DE)$.
Using $\tau$ for the moving coordinate, substitute
\begin{equation}\label{measurement}
 h(\tau)=F\,D(\tau)E(\tau)/N(\tau)^2,\qquad
 M(\tau)=\frac{\tau L(h(\tau))^2}{d\,G(h(\tau))R(h(\tau))}.
\end{equation}
Generically this has degree five. The observation $\R_i$ consists of
its eight simple ramification points on the \emph{source}, taken up to
projectivity. Neither the actual point $T$ nor any target readings are
supplied. A common critical value will be detectable.

\lead{Wall observation.}
With $b=1-A$, set
\begin{equation}\label{walls}
 A=\frac{qF}{(1+q)((1+q)^2+F)},\qquad
 \alpha_a=\frac{1+a}{ba},\qquad
 \beta_a=\frac{(1+a)^2}{b(1+Aa)}.
\end{equation}
The observation $\B_i$ is the unordered set of $0,\infty$ and
$\alpha_a,\beta_a$ for $a\in\{d,e,f\}$ on a second projective line.
Even the identities of its two endpoints are forgotten. Including them
is essential to the input used here. The signed wall rule comes from
the two ordered restrictions of
\[
 \Phi(a,c)=\frac{(1+a)^2(1+c)^2}{ba(1+a+c+Aac)} .
\]
In particular $\alpha_a=\Phi(a,0)$ and $\beta_a=\Phi(\infty,a)$.
Here $R$ denotes a determinant and $\R_i$ a critical divisor.

\newpage
\section{What is recovered}\label{statements}
Start with the consecutive frame, then a general known frame as
in Section~\ref{frames}. Work at geometric generic points in
characteristic zero. A profile is a reduced
eight-point divisor on a projective line modulo projective transformations.
Each type occupies a four-dimensional locus in the five-dimensional
space $M_{0,8}/S_8$. A \emph{placement} assigns profiles to shifts.
Images below mean irreducible closures on the indicated generic opens.

\begin{theorem}[Reconstruction]\label{main}
For two distinct shifts, the unordered pair of source profiles determines
the placement and the common plane. The same holds for an unordered pair
of wall profiles. In each case the 28 maps from $\Gr(3,5)$ to unordered
pairs are birational onto pairwise distinct images.
\end{theorem}

\noindent We call the resulting correspondence the \emph{Mullet Transform}.
On each component it is the composite of a birational inverse with a
forward map,
\[
 \{\R_i,\R_j\}\ \longleftrightarrow\ (Y,\{i,j\})\
                  \longleftrightarrow\ \{\B_i,\B_j\}.
\]
The nickname recalls \emph{business in the front, party in the back}.
The front shows two unordered sets. Behind them lie the choices of
pole pairs, sheets and signed terms. The correspondence need not
pair individual points or identify analytic sheets.

\begin{theorem}[Mixed observations]\label{mixedthm}
From $\R_i,\B_j$ at distinct shifts, the placement is generically
recoverable. If $j\ne i-3$, the common plane is unique. If $j=i-3$,
the generic fiber has four points with geometric monodromy $S_4$.
Within the separate same-flag design, the two observations determine
the five spectators and leave $T$ free.
\end{theorem}

\begin{center}\small
\begin{tabular}{@{}lrl@{}}
\toprule
Choice among sixteen observations & Count & Generic inverse\\\midrule
Two sources or two walls & 56 & One plane\\
Mixed, $j-i\in\{1,2,3,4,6,7\}$ &48& One plane\\
Mixed, $j-i=5$ &8& Four planes\\
Mixed, $i=j$ &8& One free point\\\bottomrule
\end{tabular}
\end{center}
\noindent In particular any three distinct observations suffice. Two are of
the same type at distinct flags. The types themselves are generically
distinguishable by the tests below.

\lead{Relation to the inverse Wronski problem.}
Eight general critical points on a fixed line give
$\frac15\binom84=14$ quintics up to postcomposition
\cite[\S5.3]{scherbak}. See also \cite{purbhoo} on Wronski monodromy.
Here a fiber of multiplicities $(2,2,1)$ selects a single quintic class.
The sixty choices count ways to realize this class by families of
planes. The mixed degree four counts points on one pencil.

\lead{Reading guide.}
Use \eqref{paratest} to calibrate a wall and \eqref{movecubic}
to invert a source. \hyperlink{casepicture}{Figure~6} shows why two
one-sided tests and a comparison of quadratic fields suffice.
See Proposition~\ref{orbits}, the \hyperlink{matches}{matching lemma}
and Lemma~\ref{indep}. Equations~\eqref{sextics}--\eqref{exception}
recover the plane.

\newpage
\section{The group behind one observation}\label{group}
Fix a start, and continue one generic source profile around branches of
the inverse. We use the geometric group, equivalently the Galois group
of the normal closure over the complex profile field. Each letter is a
family of planes. One letter will be specified by a tuple of four numbers.

\medskip
\noindent\includegraphics[width=\linewidth]{families.pdf}
\notefig{2}{Five possible completions of the pole fiber. Each has two
square roots (teal) and two assignments of pole pairs (orange).
A cubic then gives three choices (dark). Each dot at the bottom
represents a rational surface.}

\medskip
Write $V_5=\ker(C_2^5\to C_2)$ for the even sign changes. Set
\[
 D_5^*=(V_5\times C_2^5)\rtimes S_5,\qquad |D_5^*|=61\,440.
\]
Here $S_5$ moves the completions. The two binary groups change the
square roots and pole assignments, respectively. Denote the resulting
twenty indices by $\mathcal J$.

\begin{theorem}[Sixty surfaces]\label{sixty}
For every strictly positive frame and for a general frame, the
single-source inverse has sixty rational surfaces at each start.
Its geometric group on them is $S_3^{\mathcal J}\rtimes D_5^*$.
It is unchanged by naming all eight critical points.

Use the \emph{same} profile in several inverse problems, possibly with
different frames satisfying these hypotheses. Let $b$ be the number of distinct fractional
linear functions $\mathcal E_i$ in \eqref{signature}. The group on
the disjoint lists is
\[
 \left(S_3^{\mathcal J\times\{1,\ldots,b\}}\right)\rtimes D_5^* .
\]
Equal functions give diagonal actions on corresponding triples.
For all eight starts $b=7$ at the consecutive frame and $b=8$ at a
general frame.
\end{theorem}

\lead{The three possibilities in \hyperlink{casepicture}{Figure~6}.}
Keep a native tuple on each side. If one can change while the other
stays fixed, both its companions in the same cubic must
work. If both must move together, their companions would have to
be exchanged by exactly the same automorphisms. We will exclude
these cases without assuming the two profile groups are independent.

\newpage
\section{An unordered wall profile calibrates itself}\label{wallparse}
Suppose the parameter $A$ in \eqref{walls}, the order of the marks
and the names of all eight points are erased. Put $b=1-A$. In the
reciprocal measurement coordinate a directed wall pair satisfies
\begin{equation}\label{parab}
 x=\frac1{\alpha_a}=\frac{ba}{1+a},\qquad
 y=\frac1{\beta_a}=(x-1)(x-b),\qquad a=\frac{x}{b-x}.
\end{equation}
The common parabola encodes both the missing unit and the direction
of each pair.

\begin{lemma}\label{calib}
A general wall profile determines the two ordered logarithmic endpoints,
the native output coordinate, $A$, and the three marks as an unordered set.
\end{lemma}
\begin{proof}
Choose any affine presentation containing all eight points. Try two
points $o,t$ as infinity and zero, in that order. In the coordinate
$X(v)=(v-o)/(v-t)$ the correct choice gives a multiple $c$ of the
reciprocal coordinate. Arrange the other six points into three directed
pairs. Interpolate the unique polynomial $Y=P X^2+L X+K$ at their
three distinct first entries. For a correct arrangement
\begin{equation}\label{paratest}
 P=1/c,\qquad L=-(1+b),\qquad K=cb,\qquad \boxed{L+1+PK=0}.
\end{equation}
Conversely, on the regular open, $x=PX$ and $y=PY$ restore
\eqref{parab} with $b=PK$. A rescaling of $X$ changes $P,K$ inversely.
The native output coordinate is $1/(PX)$ on the whole line.

There are $8\cdot7\cdot6!/3!=6720$ trials. At $A=1/3$ with marks
$3,7,11$, the projectivity $v\mapsto(2v+3)/(5v+11)$ gives the following
scrambled list indexed from zero
\[
 (45/137,\ 3/11,\ 2/5,\ 69/211,\ 303/775,\ 27/71,\ 669/1697,\ 1/3).
\]
Only $o$ at index 2, $t$ at index 1 and pairs $(0,4),(3,6),(7,5)$ pass
the boxed equality. Their coefficients are $(-5/11,-5/3,-22/15)$.
Thus every wrong trial fails generically. The parameters $d,e,f,A$
are independent in every chart since for fixed $q,T,d,e,f$ the last is a
nonconstant fractional linear function of $h$.
\end{proof}

\noindent\includegraphics[width=\linewidth]{calibration.pdf}
\notefig{3}{A real configuration with $A=1/3$ and marks $-1/4,3/5,5$.
After calibration, pairing a wall from each ruling gives three points on
the same parabola. This illustration uses a different triple from the
arithmetic witness in Lemma~\ref{calib}.}

\newpage
\section{The incidence of two triples of marks}\label{walljoin}
First give the flag labels and the order within each triple. Write $v_j$
for the image of $z_j$ in the quotient by $Y$. Subscripts here are global,
starting at zero. The last relation of \eqref{chart} gives
$v_i=-e_i v_{i-2}-f_i v_{i-1}$. Substituting once gives
\begin{equation}\label{rec}
 \boxed{\ T_i=-e_{i-1} f_i,\quad d_i=e_i-f_{i-1}f_i,\quad
 q_i=f_{i+2}/e_{i+2},\quad h_i=1/e_{i+2}.\ }
\end{equation}
These are ordinary two-vector recurrences. In particular the positive
exchange $f_i f_{i+1}=e_{i+1}+(-d_{i+1})$ is a statement about marks.

\lead{Non-neighbors.}
Set $W_i=z_i+e_i z_{i-2}+f_i z_{i-1}$ and $X_i=z_i+d_i z_{i-2}$.
The triples already determine the plane by
\begin{equation}\label{meet}
 H_i=\langle W_i,W_j,X_i,z_{i-3}\rangle,\quad
 H_j=\langle W_i,W_j,X_j,z_{j-3}\rangle,\quad Y=H_i\cap H_j .
\end{equation}
Indeed $W_i$ and $X_i+T_i z_{i-3}$ span the intersection of $Y$ with
the four-space on positions $i-3$ through $i$. The triple supporting
$W_j$ has a row outside this four-space. Its intersection line with a
general moving $Y$ ranges over a dense set of lines in that triple.
Hence $W_j$ lies outside the four-space generically. Thus $H_i$ is
$Y+\langle z_{i-3}\rangle$. The two added rows have independent images
modulo $Y$ generically. This also shows that the six marks are independent.

\lead{Neighbors.}
For $j=i+1$ the triples satisfy $d_j=e_j-f_i f_j$. The entire generic
fiber is the pencil
\begin{equation}\label{pencil}
 Y(T)=\langle W_i,W_j,X_i+T z_{i-3}\rangle .
\end{equation}
The first two rows also impose $T_j=-e_i f_j$. Conversely a general
member has both triples and the freely chosen $T_i=T$. The five other
marks are independent.

\lead{The two wall scales.}
In either measured chart use local brackets $p_{ab}$ obtained by placing
the three rows in \eqref{pencil} before $Z_a,Z_b$ in a determinant.
Set $p=p_{23}$, $x=-p_{13}$, $y=p_{12}$ so $q=x/p$, $h=y/p$.
Writing $C=[234]$, we obtain
\begin{equation}\label{scale}
 A=\frac{x g}{(p+x)((p+x)^2 D(pN+xC)+g)},\qquad g=yN^2p^2.
\end{equation}
The brackets are affine in $T$. At the first shift $N,D,C$ are affine
as well. At the second they are constant. The degrees are at most six
and four respectively. The finite comparison on the next page shows
both degrees are attained. A single scale generally leaves multiple
planes. Alternatively, $q_i$ or $h_i$ alone suffices for ordered triples
because each is nonconstant fractional linear in $T$.

\newpage
\subsection{Recovering the orders and shifts}
Treat the two profiles in any input order. In the non-neighbor case
there are $8\cdot5=40$ possible ordered shifts and $6^2=36$ orders of
the two triples. Use \eqref{meet} and compute both scales for every
assignment at the two sets
\[
 \{3,7,11\},\qquad\{13,17,19\}.
\]
All 1,440 planes return their assigned marks. All 1,440 pairs of scales
are distinct. Hence the corresponding rational pairs of functions on
the six independent marks are pairwise different. Removing their
coincidence loci gives uniqueness.

For neighbors, test $d_j=e_j-f_i f_j$ in both directions. The sample
\begin{equation}\label{sampleB}
 (d_i,e_i,f_i)=(3,7,11),\qquad(d_j,e_j,f_j)=(-174,13,17)
\end{equation}
passes only in the indicated direction, with just the two possibilities
obtained by exchanging $d_i,e_i$. The relation never uses those two
entries. All other matches thus fail generically. There remain sixteen
pencils including the eight possible starts.

Substitute \eqref{sampleB} into \eqref{scale}. In all sixteen pencils
both fractions have coprime numerator and denominator of degrees six
and four respectively. Both $q_i$ and $h_i$ change between $T=2$ and
$T=3$. For each pencil, evaluate both scales at $T=2$. Equate them to
the scales in each receiving pencil and clear denominators. All recipient
equations keep their degrees. Among the $16^2$ comparisons the 240
off-diagonal polynomial pairs are coprime, and the other sixteen have
gcd $T-2$. Nonzero resultants persist generically. On the diagonal
the first nonzero subresultant bounds the gcd degree by one, and the
known point supplies a common root. The degree checks prevent an extra
solution from escaping to infinity in the specialization.

Both types of image have dimension six. Projection to the two triples has
dimension five for neighbors and six otherwise. The closures cannot
agree. A special non-neighbor sample may satisfy an accidental neighboring
identity, so a pointwise solver should still test both cases. This
establishes the wall half of Theorem~\ref{main}.

\subsection{What the wall reconstruction gives}
With $s=q/(1+q)$, $M=M(T)$ and
$\Omega=\dl s\wedge\dl A\wedge\dl M\wedge\dl d\wedge\dl e\wedge\dl f$,
the marked contribution in the original convention \cite{face,signed} is
\[
 -2\st\,\frac{s}{(s-1)(s-A)}
 \sum_{a=d,e,f}\left(\frac{M}{M-\alpha_a}-\frac{M}{M-\beta_a}\right)\Omega .
\]
The coefficient $2$ counts two tail placements. The external $-\st$ and
the ordered rule enter as conventions. Reconstruction gives the
parameters of this expression and each directed pair. A change in which
flag is being measured need not preserve this form.

\newpage
\section{Reading a source profile}\label{sourceparse}
\subsection{The critical pair selects a quintic}
Clearing $N^2$ from each of $L,G,R$ in \eqref{measurement} gives
three quadratics. At a regular plane they are separable and pairwise
coprime with nonzero constant and leading coefficients. Thus the zero
fiber has two double points and a simple point, and the pole fiber has
five simple points. We justify this open set and simplicity of the
ramification below, starting with the physical map and passing to
independent coefficients.

Try a pair of ramification points as the two double zeros. Put them at
$0,\infty$ in a coordinate $x$. The reciprocal map would have the
form $Q(x)/(x^2(x-v))$ for a polynomial $Q$ of degree five.
The six remaining critical points give a sextic $W$ up to scale.
Differentiation requires
\[
 W=x(x-v)Q'-(3x-2v)Q,\qquad W=\sum_{j=0}^6 w_j x^j .
\]
Its coefficients impose
\begin{equation}\label{pair}
 w_2v^2+2w_1v+3w_0=0,\qquad
 3w_6v^2+2w_5v+w_4=0.
\end{equation}
Conversely a common root on the regular open gives $Q$ with coefficients
in increasing order
\[
 \left(\frac{w_0}{2v},-\frac{w_2}{2},-w_3,0,
                 -\frac{w_4}{2v},\frac{w_6}{2}\right).
\]
The missing cubic coefficient is a choice of translation of the reciprocal
map. The remaining scale is immaterial. Exactly one unordered pair
passes generically and the common root is simple, as shown in
Section~\ref{pairproof}. In particular this identifies the simple
point in the same fiber. No target coordinate has been fixed.

The wall example of Lemma~\ref{calib} fails \eqref{pair} for all 56
ordered pairs, including the homogeneous test at infinity. The existence
of such a pair is a closed condition on the distinct-point locus, by
taking the product of the binary resultants over the finite choices.
The irreducible four-dimensional wall family is therefore different
from the source family. The latter has at most four parameters by the
next normalization, so the two types are generically distinguishable
in either direction.

\subsection{A finite list of possible pole fibers}
Rescale the coordinate to place the simple zero at 1 and again
translate and scale the reciprocal output. The normalized function is
\begin{equation}\label{reciprocal}
 \frac{\mathcal Q(X)}{X^2(X-1)},\qquad
 \mathcal Q(X)=X^5+c_4X^4+c_2X^2+c_1X+c_0 .
\end{equation}
The auxiliary map $\tau\mapsto h(\tau)$ in \eqref{measurement} has
degree two. Its involution exchanges the two double zeros. In the
native pole fiber it exchanges two more pairs, leaving one residual
point of that fiber outside the pairs. Call such a fiber and involution
a \emph{completion}.

\newpage
\subsection{Five completions and two binary choices}
Try a residual pole at $X=v$ and put $z=X/v$ and $Z=1/v$.
The candidate fiber in \eqref{reciprocal} has value
$\lambda=\mathcal Q(v)/(v^2(v-1))$. An involution exchanging zero and
infinity must be $z\mapsto K/z$. Thus
\[
 v^{-5}\bigl(\mathcal Q(vz)-\lambda(vz)^2(vz-1)\bigr)
 =(z-1)(z^4+Bz^3+Cz^2+BKz+K^2).
\]
Matching coefficients gives the equation and the parameters
\begin{align}
 &c_0 v^3(c_4+v)^2+(c_0+c_1v)^2=0,\label{five}\\
 &K=-\frac{c_0+c_1 v}{v^4(c_4+v)},\quad B=\frac{c_4+v}{v},\quad
 C=\frac{v(c_4+v)-\lambda}{v^2}.\nonumber
\end{align}
For example the constant and linear coefficients give $K^2=-c_0/v^5$
and $K^2-BK=c_1/v^4$. These imply \eqref{five}. Conversely the displayed
values give the factorization, using the known root $z=1$.
The five roots correspond to possible pole fibers and have no prescribed
order. They are different choices from the five sheets of a fixed map.

Choose $\sigma^2=K$ and label the two roots of
$S^2+BS+C-2K=0$ as $S_G,S_R$. They are the two pair sums. Define
\begin{equation}\label{theta}
 X_0=\frac{\sigma+1}{\sigma-1},\qquad
 X_1=\frac{\sigma+Z}{\sigma-Z},\qquad
 W_j=\frac{S_j/(2\sigma)-1}{2}\quad(j=G,R).
\end{equation}
These two signs and two labels are the binary choices. Reversing the
initial double-point order inverts $z,\sigma,Z$, and sends $S_j$ to
$S_j/K$. It negates $X_0,X_1$ and keeps $W_j$ fixed. The final
candidate list will be unchanged.

\subsection{External coefficients}\label{table}
Use $u=e/f$, $x=1/d$, $y=1/f$, $Q=1/q$, $w=T/d$. For increasing
indices let $[I]$ denote a five-row external minor and
$[I,J]=u[I]+[J]$. These are computed in local order. In particular
all minors within a shift use the \emph{actual} global abscissae.
Expansion of the physical determinants gives
\begin{align*}
 N&=f(nd+\nu T),&D&=f(ld+\delta T),\\
 E&=N+qf\{d(a_0+a_1y)+a_2+T(a_3+a_4y)\},\\
 L&=f(qL_0+hL_1),&G&=f(qG_0+hG_1),\\
 R&=L+df\{\zeta_0+q(\zeta_1+\zeta_2y)+h(\zeta_3+\zeta_4y)\}.
\end{align*}
The five scalar coefficients $\zeta_0,\ldots,\zeta_4$ are given on the next page.
A common normalization of all five-row minors cancels.

\newpage
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Coefficients & Ordered minors\\\midrule
$n,\nu,l,\delta$ & $[13478],[13467,13468],[12478],[12467,12468]$\\
$a_0,a_1,a_2$ & $[23478],[12347],-[12347,12348]$\\
$a_3,a_4$ & $[23467,23468],[12346]$\\
$L_0,L_1$ & $[12567,12568],[13567,13568]$\\
$G_0,G_1$ & $[12578],[13578]$\\
$-\zeta_0,-\zeta_1,-\zeta_2,-\zeta_3,-\zeta_4$ & $[15678],[25678],[12567],[35678],[13567]$\\
\bottomrule
\end{tabular}
\end{center}
\subsection{The cubic in the physical mark ratio}\label{cubic}
Put $v_0=l/n$, $j_0=\delta/\nu$ and let $E_0,E_\infty$ be the endpoint
values of $E/N$ at $T=0,\infty$. The roots of $L,G,R$ as functions
of $h/q$ are $\lambda_L=-L_0/L_1$, $\lambda_G=-G_0/G_1$ and $\lambda_R$.
Our four invariants are
\[
 (u,H,\lambda_R,\gamma),\qquad H=E_0/E_\infty,\qquad
 \gamma=F E_\infty/q .
\]
To see how they enter \eqref{theta}, write $v=D/N$ and
$E/N=c(v+2\ell)$. Then $h/q=(Fc/q)((v+\ell)^2-\ell^2)$.
Let $a$ be the value of $v+\ell$ at the first double zero. The coordinate
\[
 z=\sigma\frac{v+\ell-a}{v+\ell+a},\qquad
 \sigma=\frac{j_0+\ell+a}{j_0+\ell-a}
\]
sends the native pole endpoint to 1. Evaluating at zero gives
$X_0=(j_0+\ell)/a$ and $X_1=(v_0+\ell)/a$. Thus
\[
 a=\frac{j_0-v_0}{X_0-X_1},\qquad
 \ell=X_0a-j_0,\qquad J=\frac1{1-(\ell/a)^2}.
\]
At a pole pair write $v+\ell=\pm t$. The sum of the two $z$ values
is $2\sigma(t^2+a^2)/(t^2-a^2)$. Therefore
$W_j=J\lambda_L/(\lambda_j-\lambda_L)$. Clearing the equation at
$j=G$ gives the cubic in $u$
\begin{equation}\label{cubicEq}
 \begin{aligned}
 0={}&W_G(L_0G_1-G_0L_1)
 \bigl((n\delta-l\nu)^2-(X_1 n\delta-X_0l\nu)^2\bigr)\\
 &+L_0G_1(n\delta-l\nu)^2 .
 \end{aligned}
\end{equation}
For each root retain the tuple using
\begin{equation}\label{tuple}
 H=\frac{v_0+2\ell}{j_0+2\ell},\quad
 \lambda_R=\lambda_L(1+J/W_R),\quad
 \gamma=\frac{\lambda_L(j_0+2\ell)}{a^2-\ell^2}.
\end{equation}
The sign change of $a$ on reversing the initial order disappears here.
We will show that the count $5\cdot2\cdot2\cdot3=60$ is attained.
All divisions here and below are on regular opens. In particular
$a_3=u[23467]+[23468]$ uses the entire last row of \eqref{chart}.

\newpage
\section{The space of candidate planes}\label{surface}
For a fixed tuple there remain two free coordinates, $y=1/f$ and
$w=T/d$. To exhibit them, solve the two linear equations
\begin{equation}\label{affine}
 \begin{aligned}
 (1-H)Q+(a_2/n)x
   &= H(a_3+a_4y)/\nu-(a_0+a_1y)/n,\\
 \zeta_0 Q+(L_0+L_1\lambda_R)x
   &=-\zeta_1-\lambda_R\zeta_3-(\zeta_2+\lambda_R\zeta_4)y .
 \end{aligned}
\end{equation}
The first is the cleared endpoint ratio and the second the vanishing
of $R$ at $h/q=\lambda_R$. Write $Q=Q_0+Q_1 y$ and $x=x_0+x_1y$.
Equation \eqref{measurement} now gives
\begin{equation}\label{response}
 I(w)=h/q=\gamma\frac{(l+\delta w)(nH+\nu w)}{(n+\nu w)^2}.
\end{equation}
In the external five-space put
\[
 a_*=u Z_7+Z_8,\quad
 B_*=x_0 Z_1+Z_7-x_1 a_*,\quad
 D_*=Q_0 Z_1+Z_2-Q_1 a_* .
\]
By subtracting multiples of the last scaled row in \eqref{chart}, one obtains
\begin{equation}\label{surf}
 \boxed{\ Y(y,w)=\langle a_*+yZ_1,\ B_*+wZ_6,\ D_*+I(w)Z_3\rangle.\ }
\end{equation}
Conversely these formulas recover $q,h,T,d,e,f$ from the tuple and the
two parameters. Varying $y,w$ leaves the source profile fixed. Indeed in moving coordinate $t=\tau/d$ the map
\eqref{measurement} is proportional to
\[
 t\,\frac{(L_0+L_1 I(t))^2}
 {(G_0+G_1 I(t))(I(t)-\lambda_R)} .
\]
The constant of proportionality may change, and the actual point $w$ is
unobserved. We verify next that the two equations are invertible and
that the regularity conditions hold on a dense open. For this
lemma we work where the coefficient matrix is invertible.

\begin{lemma}\label{hidden}
Both $B_*$ and $D_*$ lie in the four-space $E_*=\langle Z_3,Z_4,Z_5,Z_6\rangle$.
\end{lemma}
\begin{proof}
Let $\varphi$ kill $E_*$ and have $\varphi(Z_1)=1$. Take
$y_*=-\varphi(a_*)$, $Q_*=-\varphi(Z_2)$, $x_*=-\varphi(Z_7)$.
All three scaled rows then lie in $E_*$ regardless of $w$ and $h/q$.
The determinant with rows $V,W,Z_1+qZ_2,Z_3,Z_4$ vanishes as a pencil,
as does that with rows $U,W,Z_1+dZ_7,Z_5,Z_6$. These determinants
are $E$ and $R$. Thus the two \emph{cleared} equations \eqref{affine}
hold at these values for every $H,\lambda_R$. No endpoint ratio or root
is evaluated at a zero pencil. The unique affine solution has
$Q(y_*)=Q_*$ and $x(y_*)=x_*$. Applying $\varphi$ now gives the claim.
\end{proof}

\newpage
\subsection{Why every positive frame works for one profile}\label{regular}
Use $[A*]=u[A7]+[A8]$ for prefixes of length four. Start with four
independent tuple entries and two free parameters $y,w$. We will
recover the plane and read back all six. Assume first that every
increasing five-row minor is positive. The identities below also give
nonzero witnesses on a general external frame.

\lead{The frame function.}
Write $\xi=\xi_i(u)$ and express one ratio as a function of the other,
\begin{equation}\label{signature}
 \xi=\frac{n\delta}{n\delta-l\nu}=\frac{j_0}{j_0-v_0},\qquad
 \mathcal E_i(\xi)=\frac{L_0G_1}{L_0G_1-L_1G_0}
  =k\frac{\xi-p}{\xi-q_*}.
\end{equation}
The two fractional linear maps of $u$ are invertible. Indeed the
three-term identities give
\begin{align*}
 n\delta-l\nu&=[14678][1234*],&
 \delta'\nu-\delta\nu'&=[12346][14678],\\
 L_0G_1-L_1G_0&=[15678][1235*],&
 L_0'L_1-L_0L_1'&=[12356][15678].
\end{align*}
Here primes mean differentiation in $u$. At $\xi=\infty$ the function
has a finite nonzero value $k$. In fact
\[
 \frac{[12348]}{[12347]}<\frac{[12358]}{[12357]}
 <\frac{[12368]}{[12367]}<\frac{[12568]}{[12567]} .
\]
At each step only one row of the prefix changes. The three-term
relation on the three common rows gives the strict sign.
Thus $p,q_*$ are finite and distinct.

\lead{Regularity of the inverse.}
The determinant in \eqref{affine} is
$(1-H)(L_0+L_1\lambda_R)-a_2\zeta_0/n\ne0$.
Consider simultaneous vanishing of the two expressions
\[
 Q+(a_0+a_1y+a_2 x)/n,\qquad Q+(a_3+a_4y)/\nu .
\]
Indeed, multiplying their difference by $n\nu$ gives
\[
 [1234*]\big([34678]+[13467]y-x\nu\big)
\]
by expansion. This forces $x=([34678]+[13467]y)/\nu$.
Both $x,Q$ would be independent of $\lambda_R$, so
$L_1 x=[35678]+[13567]y$ by \eqref{affine}. This is impossible since
$[13467]L_1-[13567]\nu=[13456][13678]\ne0$.
Hence both endpoints are nonzero by their prescribed ratio.
The slope of $R$ cannot vanish either. That would force the same
last equation, fixing $x$ and then $Q$ independently of $H$, so both
endpoints would vanish.

If $Q=0$ or $x=0$, the second equation again fixes the other
independently of $H$. This gives the same contradiction.
Now $I$ in \eqref{response} recovers $h/q$ and all six chart entries
are defined. The inverse identities recover all inputs. The rational
change of six coordinates is therefore birational.

\newpage
\subsection{Degree sixty before naming the points}\label{degree}
Order the double zeros. In the previous notation
\[
 \ell=\frac{Hj_0-v_0}{2(1-H)},\qquad
 a^2=\ell^2+\frac{\lambda_L(j_0+2\ell)}{\gamma}.
\]
The right side for $a^2$ has a simple pole in the independent parameter
$\gamma$. Choosing $a$ gives a genuine quadratic extension. Put
$X=X_0$, $m=X_1-X_0$ temporarily. We have
$\ell/a=X+m\xi$. The cubic equation \eqref{cubicEq} becomes
\begin{equation}\label{movecubic}
 \boxed{\quad W_G=g_i(\xi)=
 \frac{\mathcal E_i(\xi)}{(X+m\xi)^2-1}.\quad}
\end{equation}
In particular the ordered tuple has independent coordinates
$(X,m,\xi,W_R)$, by \eqref{signature} and \eqref{tuple} in one
direction and the defining formulas in the other. The poles of
$g_i$ are distinct generically and avoid the zeros $p,\infty$ of
multiplicities one and two. Replacing $\xi$ by $W_G$ has degree three.

The next change, from $(X,m,W_G,W_R)$ to $(v,\sigma,S_G,S_R)$,
is birational by \eqref{theta}. These variables freely specify
\[
 (z-1)(z^2-S_G z+\sigma^2)(z^2-S_R z+\sigma^2).
\]
Substitute $z=X'/v$, multiply by $v^5$ and add the unique multiple
of $(X')^2(X'-1)$ which erases the cubic coefficient. This gives
$\mathcal Q(X')$ in \eqref{reciprocal}. Equivalently the new numerator
comes from the physical poles by choosing a translation of the
reciprocal map. Both pairs are simple and distinct, generically
avoiding $0,1,Z,\infty$, by independence. The same coordinates
give two distinct double zeros and a separate simple zero, since
the change from the moving coordinate via $D/N$ to $z$ is projective.

Conversely, the four coefficients recover these data up to the
choices in \eqref{five} and \eqref{theta}. They are thus independent.
There are five distinct roots generically, as seen at
$(c_0,c_1,c_4)=(1,0,0)$, and the pair-sum equation has discriminant
of nonzero slope in $c_2$. Equivalently its roots $S$ obey
\begin{equation}\label{yline}
 c_2=v^2\{(v-1)(B-2K+S^2+BS)-vB(1-K)\}.
\end{equation}
All five roots give both signs and both labelings. These twenty
inversions are regular generically by the formulas and independence.
A proper closed set of the four free coordinates cannot dominate the
coefficient space. This proves degree sixty over the coefficients.

\lead{Consequence for scalar readings.}
After verifying the order issue in Section~\ref{pairproof} this gives
the following bound on the unordered problem.
\begin{cor}\label{minimum}
Even with the shift supplied, adjoining any two rational scalar
measurements of the plane to the source profile leaves either a
positive-dimensional fiber or a generic degree divisible by sixty.
\end{cor}
\begin{proof}
If the six readings have full dimension, the two scalars are algebraically
independent over the profile field and hence over the finite tuple
extension. Adjoining them preserves its degree. Take degrees up to
the plane field. In smaller dimension the fiber has positive dimension.
\end{proof}
The bound is sharp by taking $y,w$. Three calibrated marks suffice
at any ordinary mixed placement, even with their order and the
observing shifts forgotten, by Sections~\ref{mixed}--\ref{rigid}.

\newpage
\section{The distinguished pair and its complement}\label{pairproof}
At $(c_0,c_1,c_2,c_4)=(13,14,4,5)$ modulo 17, differentiation of
\eqref{reciprocal} gives the eight distinct points
$\infty,0,2,4,6,8,14,16$. Use representatives $(x,1)$ and $(1,0)$.
For each pair $a,b$ in list order take the sextic
$\prod_{r\ne a,b}\det(a+tb,r)$. The homogeneous resultants in
\eqref{pair}, in lexicographic order of index pairs, are
\[
\begin{array}{rrrrrrr}
0&8&14&9&5&11&13\\
3&16&16&2&12&4\\
16&1&6&1&1\\
2&5&5&7\\
13&3&16\\
8&6\\
8
\end{array}
\]
The first gcd is $t-1$. The high quadratic has degree two even
when the other drops degree. The six simple roots lift simultaneously
in the completed local ring of the coefficients at this sample by
simple-root lifting. Thus every wrong resultant is nonzero generically,
and the true pair has just one simple common root, since one exists
by construction.

It follows that the ordered profile has field $\CC(c_0,c_1,c_2,c_4)$.
Reversal uses $X\mapsto1/X$ in \eqref{reciprocal} and sends
\[
 (c_0,c_1,c_2,c_4)\ \longmapsto\
 (1/c_0,c_4/c_0,c_2/c_0,c_1/c_0).
\]
It acts nontrivially. An automorphism fixing the pair in order also
fixes the recovered simple point, hence is trivial. The order therefore
costs degree two on both sides. The unordered inverse still has
sixty tuples.

\lead{The other six points.}
Fix the three coefficients other than $c_2$. The remaining points
satisfy $c_2=F_*(X)$ with
\begin{align*}
 F_*&=2X^3+(c_4-3)X^2-2c_4X-2c_1/X+(c_1-3c_0)/X^2+2c_0/X^3,\\
 X^4F_*'&=2(X-1)(3X^5+c_4X^4+c_1X+3c_0).
\end{align*}
The finite critical points of $F_*$ are simple generically, already
at $(c_0,c_1,c_4)=(1,0,0)$. Equalities between critical values would
persist upon differentiation in $c_4,c_1$. The chain terms vanish,
so distinct points would have sum and reciprocal sum two, forcing
both to equal 1. The six finite branches are therefore simple.
Their transpositions generate $S_6$ even over the algebraic closure of
the three fixed coefficients. Indeed finite loops generate, the cover
is connected, and the graph of these transpositions is connected.

\newpage
\section{Five completions with an even sign condition}\label{signedfive}
We work first over $\CC(c_0,c_1,c_4)$. Adjoin $s$ with $s^2=-c_0$
and set $b_0=c_1/s$. Write $P(v)$ for the monic polynomial in
\eqref{five}, obtained by dividing by $c_0$. For each root $v_i$ put
\[
 t_i=\frac{c_0+c_1v_i}{sv_i(c_4+v_i)}.
\]
The equation gives $t_i^2=v_i$. Substitution yields
\begin{equation}\label{signs}
 t_i^5+c_4 t_i^3-b_0t_i^2+s=0,\qquad
 K_i=-s/t_i^5,\qquad \prod_i K_i=1.
\end{equation}
Conversely the five roots square to the five completions. Opposite roots
would require both $t^2=-c_4$ and $s=b_0 t^2$.

Vary $s$ with $b_0,c_4$ fixed and general. This is a connected
degree-five polynomial cover. At $s=0$ one double root joins three
simple nonzero roots. The conjugates of the resulting transposition
make a graph with components of equal size. Since five is prime the
graph is connected. Thus the action is $S_5$ already after this
extension of the base.

Choose $\sigma_i^2=K_i$ with product one. Set $s=\tau^2$ near zero.
The two coalescing roots now have order one in $\tau$ and the
others order zero. Their five $K_i$ therefore have orders
$-3,-3,2,2,2$. A loop in $\tau$ fixes every completion and flips
exactly two signs. Conjugation gives every pair flip. The product
relation holds over the original field. Hence the group of signed
completions is exactly $V_5\rtimes S_5=W(D_5)$.

\subsection{Which cubics stay irreducible?}\label{quarticconst}
Let $L$ split all five $v_i,\sigma_i$ over the three coefficients.
Every irreducible cubic over $\CC(v,\sigma)$ stays irreducible over
$L$. To see this, take $B$ as a free variable over $\CC(v,\sigma)$,
using $c_0=-v^5K^2,\ c_1=v^4(K^2-BK),\ c_4=v(B-1)$.
For any other completion put $v'=vr^2$. Up to a scalar, $P(vr^2)$
is $(r^2-1)$ times the product of
\[
 r^4+r^3+Br^2+Kr+K
\]
and its reflection in $r=0$. The odd terms $r(r^2+K)$ recover $r$
from $r^2$ on the first quartic. Its map
$B=-r^2-r-K/r-K/r^2$ has four simple finite critical points since
$K=r^3(2r+1)/(r+2)$ is separable of degree four.
A shared value would give equal $(r+1)/r^2$ by differentiation in
$K$, then equal $r^2+r$. Distinct roots would have sum $-1$ and
product one, impossible as $K$ varies.

The finite loops of the quartic
generate $S_4$ even over algebraically closed constants, as in
Section~\ref{pairproof}. Equivalently the quotient by finite inertia
cannot be a nontrivial connected cover of the line branched only at
infinity, by Riemann--Hurwitz. The splitting degree cannot increase
over $\CC(v,\sigma)(B)$. Thus adjoining the quartic splitting field
is disjoint from extending the constants, by equality of degrees.
The remaining square roots have degree a power of two. Hence no
irreducible cubic over those original constants acquires a root.

\newpage
\subsection{A geometric interpretation of the signs}\label{pencilgeom}
The parity condition has a geometric meaning. At the five singular
members of one pencil of quadrics, the two signs represent a choice of
ruling. The pencil is defined by the observed profile and requires no
external frame.

\lead{The pencil.}
We apply the trace construction for degree-four del Pezzo surfaces
\cite[\S2, (3)]{ms} to the particular square classes $1/K_i$.
On polynomials $r$ of degree at most four, let $r_i=r(v_i)$ and set
\begin{equation}\label{forms}
 Q_0^*(r)=\sum_i\frac{r_i^2}{K_iP'(v_i)},\qquad
 Q_1^*(r)=\sum_i\frac{v_i r_i^2}{K_iP'(v_i)} .
\end{equation}
The coefficients are symmetric in the roots in the power basis.
The base intersection is smooth since dependent gradients would
force support in a single coordinate. The singular forms are
$Q_1^*-v_iQ_0^*$, each of rank four. Modulo the radical in the
basis $1,X,X^2,X^3$ their determinants are
\[
 \prod_{\substack{j<l\\ j,l\ne i}}(v_l-v_j)^2
 \prod_{j\ne i}\frac{v_j-v_i}{K_jP'(v_j)}
 =\frac1{\prod_{j\ne i}K_j}=K_i .
\]

For a quotient matrix $G$ let $(\mathcal J_G u)\wedge w
=(\wedge^2G)(u,w)\,{\rm vol}$ on bivectors, using this basis volume.
In a diagonal basis $\mathcal J_G^2=\det G$ and the formula is
basis-covariant with its stated volume. On decomposable bivectors it
takes a plane to its orthogonal complement. Maximal isotropic planes
are eigenlines with the two eigenvalues distinguishing the two rulings.
Indeed on a split quadric $\det M=0$ in two-by-two matrices, lines
fix the left or right rank-one factor. Transposition has determinant
$-1$ and exchanges the eigenvalues.

\lead{Sixteen simultaneous sign choices.}
Each system $\sigma_i^2=K_i,\ \prod_i\sigma_i=1$ gives a line
$r_i=\sigma_i(A+Bv_i)$ on the surface. Indeed
$\sum_i v_i^j/P'(v_i)=0$ for $0\le j\le3$ by Lagrange interpolation.
These sixteen lines are distinct. Two sign systems agree in at
least three entries after an optional common negation. A shared
point then forces the two linear polynomials to agree, and they must
vanish wherever the signs differ. A nonzero linear polynomial has at
most one zero. Thus distinct lines meet exactly when the original
product-one systems differ at four entries, giving five neighbors
per line.

\medskip\noindent\includegraphics[width=\linewidth]{signs.pdf}
\notefig{4}{Edges denote intersection. From one chosen line $L$, index
a neighbor by the one unchanged sign. Each of the ten remaining lines
changes exactly two signs and meets those two neighbors. Among these
ten lines, disjoint pairs meet, giving the Petersen graph.}

\newpage
\subsection{Reversing the order and distinguishing the labels}

Let $D_v=\prod_i v_i$. For $v_i'=1/v_i,\ K_i'=1/K_i$, use the
involution $r_i'=r_i/(K_i v_i)$. Since
$P_{\rm rev}'(1/v_i)=P'(v_i)/(v_i^3 D_v)$ the forms exchange up to
$D_v$. The singular form scales by $-D_v/v_i$. On its quotient the
determinant of the change is
\[
 \prod_{\substack{j<l\\j,l\ne i}}
 \frac{v_l-v_j}{1/v_l-1/v_j}\prod_{j\ne i}(K_jv_j)^{-1}
 = K_i(D_v/v_i)^2 .
\]
Each eigenvalue scales by the squared form multiplier divided by this
determinant. Thus $\sigma_i$ goes to $1/\sigma_i$, exactly as in
\eqref{theta}. The pencil and rulings descend with the signed choices.
In the line formula the change simply exchanges $A,B$.

\lead{Two orders of the pole pairs.}
Now vary $c_2$ over the field $L$ of Section~\ref{quarticconst}. The
discriminant of the pair-sum equation in $S$ has slope
$4/(v^2(v-1))$ by \eqref{yline}. Its zero at completion $i$ is
\[
 b_i=v^2\{(v-1)(B-2K-B^2/4)-vB(1-K)\}.
\]
The five $b_i$ are distinct and avoid the six finite branch values of
$F_*$ in Section~\ref{pairproof}. Indeed at $(c_0,c_1,c_4)=(1,0,0)$,
$P(v)=v^5+1$, $B=K=1$ and $b_i=5v^2(1-v)/4$. The value $5/2$
at $v=-1$ occurs only there. The other roots are primitive tenth roots
and satisfy no cubic over the rationals. The six branch values are
$-2$ and $5v^2(v-1)$ at those five roots, all different from $5/2$
by the same test. No denominator vanishes here. The $S_5$ action
is transitive both on completions and on distinct ordered pairs,
so these two nonidentities suffice generically.

A loop about $b_i$ exchanges just those two labels, fixing the
six critical names. Conversely the critical transpositions at the
six finite branch values act without moving any labels. We therefore
have $D_5^*\times S_6$ on these data over the ordered coefficients.
All five label flips are available individually.

\lead{Orders within a pair.}
The polynomial $z^2-Sz+K$ has a double root at $S=2\sigma$ for
either sign. The ten corresponding $c_2$ values are distinct. At the
same completion this follows from the term $BS$ in \eqref{yline}.
Between two completions, reverse the first sign together with an
unused third one to break a proposed equality. The ten form a single
orbit, so they miss both invariant sets of sizes five and six above.
The label extension is unramified there. A small loop upstairs exchanges
just the two roots of the chosen pair among these pairs. It may move
cubic roots. We next separate that action.

\newpage
\section{Moving branch values recover the frame function}\label{critical}
The last stage is the cubic \eqref{movecubic}. Fix a signed completion
and allow $X=X_0$ and $m=X_1-X_0$ to vary. These are independent
coordinates for $\CC(v,\sigma)$. Put $z=\xi$, $A=X+mz$ for this
calculation. The critical points over nonzero values satisfy
\begin{equation}\label{criticalcubic}
 (p-q_*)(A^2-1)-2mA(z-p)(z-q_*)=0 .
\end{equation}
It is primitive and linear in $m$ in the independent variables
$A,z,m$, hence irreducible. Substitution $A=X+mz$ preserves this
property. The result has degree three in $z$. The three roots are
simple generically and away from poles and zeros. Their values
are distinct since a cubic fiber cannot contain two double points.
They form an irreducible triple, even over $L$ by
Section~\ref{quarticconst}.

\lead{A recovery formula.}
Take one of these critical values $w_c$ as an algebraic function of
$X,m$. Derivations extend uniquely in characteristic zero. The
derivative through the critical point vanishes, so
\begin{equation}\label{derivative}
 \boxed{z=\frac{\partial_m w_c}{\partial_X w_c}},\qquad
 \mathcal E_i(z)=w_c\big((X+mz)^2-1\big).
\end{equation}
Indeed $\partial_X w_c=-2A\mathcal E_i(z)/(A^2-1)^2\ne0$
generically. The recovered argument is nonconstant by
\eqref{criticalcubic}. Even one common nonzero critical value
as a moving function forces the two frame functions to agree.

\lead{Opposite signs.}
Changing $\sigma$ to $-\sigma$ replaces $X,X+m$ by
$1/X,1/(X+m)$. Keeping $S$ sends $w_c$ to $-1-w_c$.
If the resulting triples shared an entry they would agree as sets by
irreducibility. Let $m\to0$ with $X$ general. In the variable $A$
the map is
\[
 k\frac{A-(X+mp)}{(A-(X+mq_*))(A^2-1)} .
\]
The critical points approach $0,X,X$. At the last two, $A-X$ has
order $m^{1/2}$, since the lowest terms in the critical equation are
$(p-q_*)m(X^2-1)-2X(A-X)^2$. The limiting values are
\[
 -k,\qquad k/(X^2-1),\qquad k/(X^2-1).
\]
If the other multiplier is $k'$, the simple limits require $k'=1-k$.
The double ones require
$k'/(X^{-2}-1)=-1-k/(X^2-1)$ identically. This gives $k'=k=1$,
a contradiction.

\newpage
\subsection{Separating all the cubic permutations}\label{separation}
Each sign, completion and distinct frame function gives three values
$S=2\sigma+4\sigma w_c$. At one completion they are all distinct by
the preceding tests. Passing to $c_2$ by \eqref{yline} can identify
two different $S$ only if they sum to $-B$. This is impossible since
$B$ is independent of $v,\sigma$ and the two values are algebraic
over $\CC(v,\sigma)$. The triples in $c_2$ are still irreducible over
$L$, as their three entries remain distinct. In particular they miss
all the $L$-rational values, including the five label and ten pole
collisions.

If triples from different completions shared an entry, irreducibility
over $L$ would identify the two sets. Flip the first sign together
with a third unused sign. This would identify triples at opposite
signs of the first completion, which we just excluded. Also, the six
finite branch values of $F_*$ miss every triple. Otherwise that
invariant set would contain an entire triple and, by reversal of a
sign, a second disjoint triple. Yet the set already contains the
$L$-rational value $F_*(1)$.

\lead{One transposition at a time.}
Adjoin the five completions, their square roots and their pair labels.
Over $L(S)$ the chosen cubic is irreducible by the degree of
\eqref{movecubic}. Indeed $c_2$ is quadratic in $S$ and $W_G$ is
affine in $S$. The labels at the other four completions give an
extension of degree a power of two. Thus every cubic still has
transitive group over this common field.

Over one of the three chosen branch values of $c_2$, take a place
with the corresponding $S$ as the $G$ label. The map from $S$ to
$c_2$ is unramified here. Neither the other root $-B-S$ nor any
argument of another distinct triple is a branch input. This also
excludes their shared zero value, which would impose a pole
collision. A loop there interchanges just two roots of the one
cubic, with the same action on its copies for equal frame functions.
It fixes every critical order and every pole order.

Conjugate by a label exchange to reach the other label. Conjugating
within a transitive action on the three roots gives every transposition
in that factor. We may use transitivity before imposing any orders on
critical or pole points, since the subgroup fixing all these orders
is normal. The isolated permutations stay isolated. We have therefore
produced all the individual $S_3$ factors even with these orders fixed.
This proves independence despite the common branching at $W_G=0$.

The upper bound is the action on nested choices. Equal frame functions
give literally the same cubic in $z$. All kernels have their full
allowed sizes, so the group over the ordered coefficients fills the
semidirect product in Theorem~\ref{sixty}. If orders within pole
pairs are desired the normal subgroup acquires $C_2^{10}$ as a direct
factor, with the ten coordinates permuted by completion and pair.

\lead{An exact example of separation.}
As a check, choose $t_i=4,15,24,-40,-3$ in \eqref{signs}. Their
polynomial is $t^5-1213t^3+15588t^2-172800$.
Vary $c_2$. For a fixed start and completion, take the union of the
two triples of nonzero branch values in $c_2$, one triple for each
sign. This gives a sextic. For each of the two frames on the next
page all forty sextics are squarefree. Among the forty, the only
shared factors are the five entire sextics for starts 0 and 7 at the
first frame. All avoid the critical, label and pole collisions. This
is an illustrative specialization. The derivative argument proves
separation for every pair of distinct frame functions.

\newpage
\subsection{Descent and comparison across starts}\label{descent}
Reversing the two distinguished points inverts $v,Z,\sigma$, sends
$K$ to $1/K$, $S$ to $S/K$, and negates $X_0,X_1$. Both $W_G,W_R$
and the coordinate $\xi$ are unchanged. In \eqref{tuple} the sign
of $a$ reverses and $\ell$ is fixed. Thus reordering identifies the
same sixty surfaces. The square roots with product one still have
product one after inversion. The pole labels correspond by inversion
as well. The unordered group on the surfaces cannot grow beyond the
upper bound already attained.

Including the critical names adds an independent $C_2\times S_6$.
Indeed the ordered calculation attained the product with $S_6$ and
reversing the two distinguished points acts on a separate two-element
set. This proves the group assertion of Theorem~\ref{sixty}.

\lead{Which functions agree?}
The table gives $(k,p,q_*)$ of \eqref{signature} on the two moment
frames with abscissae $1,\ldots,7,M_*$. It follows directly from
five-row determinants.
\begin{center}\small
\begin{tabular}{@{}rll@{}}
\toprule
Start & $M_*=8$ & $M_*=9$\\\midrule
0 & $(64,5/2,-38)$ & $(56,16/7,-32)$\\
1 & $(32,1,-14)$ & $(22,10/11,-10)$\\
2 & $(64/7,1/2,-34/7)$ & $(155/14,15/31,-45/7)$\\
3 & $(256,3/8,-234)$ & $(156,8/13,-134)$\\
4 & $(192/7,7/2,-38/7)$ & $(57/2,64/19,-13/2)$\\
5 & $(96,1,-74)$ & $(58,20/29,-44)$\\
6 & $(64/7,5/14,-38/7)$ & $(10,25/64,-95/16)$\\
7 & $(64,5/2,-38)$ & $(64,5/2,-38)$\\\bottomrule
\end{tabular}
\end{center}
The first column gives seven different functions. The second proves
that all eight differ on a general known frame.

\begin{cor}\label{transfer}
Given a tuple or a plane producing it, a tuple for the same profile
at another specified start can be chosen rationally exactly for equal
frame functions. That choice is unique.
\end{cor}
\begin{proof}
The stabilizer of the first letter fixes no letter on the second list
when the triple factors are independent. For equal functions it fixes
exactly the corresponding letter. Passing from the tuple to the plane
adjoins two free variables and preserves this stabilizer.
\end{proof}
\noindent The correspondence keeps $X_0,X_1,\xi,W_R$.
For the tie of starts 0 and 7 one obtains $u_7=3u_0/7$ by equating
the two functions $\xi_0(u_0),\xi_7(u_7)$.
In either direction write $\kappa=v'_0/v_0,\ \eta=\lambda'_L/\lambda_L$.
Then $j'_0=\kappa j_0$, and
\[
 H'=H,\qquad\lambda'_R=\eta\lambda_R,\qquad
 \gamma'=(\eta/\kappa)\gamma .
\]

\newpage
\section{Which choices can remain together?}\label{blocks}
A block of a permutation group is a subset whose translates are
equal or disjoint. Fix a letter in the sixty-sheet inverse. We call
it the native tuple when it comes from the generating plane. Its
\emph{mates} are the other two roots of the same cubic.

\begin{prop}\label{orbits}
The stabilizer orbits on the sixty tuples have sizes
$1,2,3,3,3,48$. Every nonsingleton block through the native tuple
contains both mates. The intermediate fields from the source profile
to one tuple have degrees over the profile
\[
 1,\quad 5,\quad 10\ \text{(three fields)},\quad 20,\quad 60 .
\]
All but the indicated three are unique.
\end{prop}
\begin{proof}
Inside a triple the group is $S_3$. A block meeting a second triple
contains the first in full, because every permutation inside the first
fixes the outside point. The same holds for each triple met. Among
the twenty triples, translations at one completion can act independently
of a second. For a sign change use a third completion for compensation.
So a block meeting two completions includes both in full and projects
to a block of $S_5$, hence the whole set.

Inside one completion the regular four-group has exactly the subgroup
blocks. Its three subgroups of order two record one of the two bits or
their sum in compatible coordinates. This gives the list by
Galois correspondence, since intermediate subgroups containing a
point stabilizer correspond to blocks through that point
\cite[Prop.~2.6]{alr}. With the native point fixed, its two mates
are interchangeable. The other three triples at that completion
each remain in place and have full internal action. At the remaining
four completions all 48 letters can be exchanged transitively.
\end{proof}

\medskip\noindent\includegraphics[width=\linewidth]{orbits.pdf}
\notefig{5}{The six orbits of a point stabilizer. Each group of three
points is a cubic. At the native completion the two mates move together.
For the other four completions all 48 points lie in a single orbit.}

\lead{What this buys.}
Over the field of the given plane the two free coordinates in
\eqref{surf} do not change the tuple stabilizer. Thus the two mates
define a genuine quadratic extension. No other tuple except the
native one and its two mates is defined over this quadratic field.

\newpage
\subsection{One alternative root tests sixty possibilities}\label{rank}
Let $\mathbb F=\CC(\Gr(3,5))$ be the plane field. Write
$R_i\subset T_i\subset\mathbb F$ for the profile and tuple fields at
start $i$. Let $B$ be the field of the supplied observations at
specified starts. Work in an algebraic closure of $\mathbb F$.

\hypertarget{matches}{}
\begin{matching}
Let $G_i,G_j$ act transitively on finite lists with native letters
$x_i,x_j$. On each side suppose every nonsingleton block through
the native letter contains its two mates, the unique size-two orbit
of its stabilizer. Let $H\le\Gamma\le G_i\times G_j$ with $H$
projecting onto both native stabilizers. Suppose the $\Gamma$-orbit
of $(x_i,x_j)$ excludes a mate on each side with the opposite
letter fixed. Then the orbit is a singleton unless the two mate
pairs are isomorphic as $H$-sets.
\end{matching}
\begin{proof}
The orbit of a letter under a subgroup containing its stabilizer
is a block. Indeed $ghx=h'x$ for subgroup elements $h,h'$ puts
$(h')^{-1}gh$ in the stabilizer, hence $g$ in the subgroup.
Apply this to each projection of $\Gamma$, then to the projection
of the subgroup fixing the opposite letter. All contain the
respective image of $H$. The latter two blocks must be singletons
by the exclusions. Thus no row or column repeats, by transitivity
on the orbit. A nonsingleton orbit would give an equivariant
bijection of two nonsingleton blocks. Their unique size-two
$H$-orbits must correspond.
\end{proof}

\hypertarget{casepicture}{}\par\noindent\includegraphics[width=\linewidth]{matching.pdf}
\notefig{6}{A second entry in the native row or column forces both
mates. A matching would identify the two actions on the mates.}

\lead{Two sources.}
Put $B=R_i R_j$. Take $G_i,G_j$ from Theorem~\ref{sixty} and
$\Gamma,H$ the joint images of automorphisms over $B,\mathbb F$
respectively. Pure transcendence of $\mathbb F$ over either
tuple field gives both stabilizers, even if $\mathbb F/B$ has
positive transcendence degree. Proposition~\ref{orbits} supplies
the blocks. The tests in Section~\ref{mixed} exclude the one-sided
changes. Isomorphic mate pairs have the same kernel of the
action over $\mathbb F$, hence the same quadratic field.
Lemma~\ref{indep} and Section~\ref{frames} exclude this.
By separability both tuples descend to $B$.

\lead{One source and three wall marks.}
Take $B$ generated by a source and the unordered numerical triple.
The field $B'$ with the marks named is a normal splitting extension
inside $\mathbb F$. Exclude one mate with the actual ordered marks.
Then the tuple cannot move over $B'$ by the same block argument.
If it moved over $B$, one of its conjugates would be a mate, and
normality would put that mate in $B'\subset\mathbb F$. This contradicts
the quadratic degree. Thus the tuple descends even before the marks
are ordered. Now test the six orders on this tuple.

At the same start the ordered marks give $u=e/f$ directly and
exclude the two other cubic roots, since \eqref{signature} is invertible.
The argument for unordered marks is unchanged.

\newpage
\section{Eight different quadratic extensions}\label{quadratic}
Write $A_0=a^2$ for the square in Section~\ref{degree}, distinct
from the wall scale $A$. In a native tuple set
\[
 c=j_0+\ell,\quad b=v_0-j_0,\quad z_0=\frac{j_0}{j_0-v_0},\qquad
 W_G=\frac{A_0}{A_0-\ell^2}\frac{\lambda_L}{\lambda_G-\lambda_L}.
\]
Equation \eqref{movecubic} is equivalent to
\begin{equation}\label{mate}
 W_G(z-q_*)\big((c+bz)^2-A_0\big)-k A_0(z-p)=0 .
\end{equation}
All coefficients belong to $\mathbb F$. Divide by $z-z_0$ and let
$\Delta_i$ be the discriminant of the remaining quadratic. Its splitting
field is $\mathbb F(\sqrt{\Delta_i})$.

\begin{lemma}\label{indep}
For the consecutive moment frame the eight square classes of the
$\Delta_i$ in $\mathbb F$ are independent.
\end{lemma}
\begin{proof}
Take two planes, each given in start zero by
\begin{equation}\label{witness}
 (q,h,T,d,e,f)=(2,h,-1,-3,4,5),\qquad h=6,7 .
\end{equation}
Transform the same planes into each of the eight charts using the
ratios in Section~\ref{real}, converting the signs of $T,d$ back.
All $r_i=\Delta_i(6)/\Delta_i(7)$ are finite and nonzero, with unit
numerators and denominators at the primes below. Each row records
one for a nonsquare and zero for a square, in start order $0,\ldots,7$.
\begin{center}
\begin{tabular}{@{}rc@{\qquad}rc@{}}
\toprule
Prime & Bits & Prime & Bits\\\midrule
41 & \texttt{00001010} & 139 & \texttt{01001010}\\
61 & \texttt{11000010} & 149 & \texttt{11010111}\\
109& \texttt{10011010} & 157 & \texttt{11000000}\\
131& \texttt{10111010} & 193 & \texttt{01100110}\\\bottomrule
\end{tabular}
\end{center}
These rows have rank eight over $\mathbb F_2$. No nonempty product of
the $r_i$ can be a rational square.

If a product of the $\Delta_i$ were a square over the complex
function field, it would be a rational constant times a square over
the rational function field defined over $\mathbb Q$. Indeed distinct
rational irreducibles stay relatively prime and are geometrically
squarefree in characteristic zero. Factor numerator and denominator
to see that each exponent is even. At each evaluation point this
square root after removing the constant must be a unit as well, by
normality of the local ring. The constant cancels in the ratio.
This contradicts the table.
\end{proof}
Only distinctness is needed to rule out a matching. Section~\ref{frames}
extends independence to a general known frame.

\newpage
\subsection{A rational point on the quadratic cover}\label{make}
To change the tuple at $i$, put $(2,h,-1,-3,4,5)$ in the chart
at \emph{that} start. As $h$ varies, $\ell,j_0,v_0,z_0$ stay fixed
and $A_0-\ell^2$ is proportional to $1/h$. Prescribe $u'=2$ and
put $z_2=\xi_i(2)$. Since $c+bz_0=\ell$, requiring the same $W_G$
at $z_0,z_2$ gives
\begin{equation}\label{prescribe}
 A_*=\frac{\mathcal E_i(z_0)(c+bz_2)^2-\mathcal E_i(z_2)\ell^2}
 {\mathcal E_i(z_0)-\mathcal E_i(z_2)},\qquad
 h=\frac{A_0|_{h=1}-\ell^2}{A_*-\ell^2}.
\end{equation}
Now $A_0=A_*$. For each of the eight starts the leading coefficient,
residual discriminant and value of the residual quadratic at $z_0$ are
nonzero. All denominators used here are units at the samples.
Dividing the quadratic by its leading coefficient gives a monic
irreducible equation over the function field. Over a localized chart
ring the quotient embeds in that field extension by monic division.
Thus one nonzero evaluation on this cover excludes an identity on
either conjugate.

\lead{Carrying the tuple.}
With primes indicating the data at $u'=2$, put
\[
 \kappa=\frac{j_0'-v_0'}{j_0-v_0},\quad
 \ell'=\kappa(j_0+\ell)-j_0',\qquad A_0'=\kappa^2 A_* .
\]
Indeed scaling $a$ by $\kappa$ keeps $X_0,X_1$ fixed. Equation
\eqref{prescribe} keeps $W_G$ fixed. Keep $W_R$ also, and use
\eqref{tuple} to get $H',\lambda_R',\gamma'$ without extracting any
square root. The actual quintics are proportional upon replacing the
moving coordinate $w$ by $(\nu/n)(n'/\nu')w$, as one can check by
substitution in \eqref{response} and the formula after \eqref{surf}.

\medskip\noindent\includegraphics[width=\linewidth]{mate.pdf}
\notefig{7}{One horizontal level at start 4. We plot the right side of
\eqref{movecubic} in the form
$A_*\mathcal E_4(z)/((c+bz)^2-A_*)$, with different scales on the
two panels. The native root is 8. Prescribing $u'=2$ places a mate at
$76/11$. The other one is $-115867/7700$.}

\newpage
\section{Testing incidence without enumerating tuples}\label{mixed}
Start with a candidate tuple at $i$. Put
$P=(n+\nu w)^2,\ J_*=\gamma(l+\delta w)(nH+\nu w)$ in \eqref{surf}
and write
\[
 p(U,V)=\det(a_*+yZ_1,\ B_*+wZ_6,\ P D_*+J_* Z_3,\ U,V).
\]
Every bracket has bidegree at most $(1,3)$ in $y,w$.

\lead{Two sources.}
Use primes for the second tuple and the local labels in the other
chart. Three necessary equations are
\[
 p(Z'_1,a'_*)=p(B'_*,Z'_6)=p(D'_*,Z'_3)=0.
\]
Indeed the second version of \eqref{surf} has a row in each of
these three spans. This test discards the constraint linking the
moving coefficients on the second side.

\lead{A source and three ordered wall marks.}
Put $W'=Z'_1+e' Z'_7+f' Z'_8$ and let $e_1,e_5$ denote the first
and last standard basis vectors of the ambient five-space, fixed
independently of the shifts. We impose
\[
 p(W',e_1)=p(W',e_5)=p(Z'_1+d'Z'_7,Z'_6)=0 .
\]
The first two hold since $W'$ belongs to the plane. We omit the
wall scale. We will take care of relative shift five separately
and always order source pairs at separation three or five so that
their directed difference is five.

\lead{The two sextics.}
For the remaining distinct shifts write the three equations as
$a_k(w)+y b_k(w)=0$ and form $m_{jk}=a_jb_k-a_kb_j$.
The polynomials
\begin{equation}\label{sextics}
 m_{12}+2m_{13}+3m_{23},\qquad
 m_{12}+5m_{13}+7m_{23}
\end{equation}
must both vanish. In every use of this test the two polynomials
have degree six at the samples specified below. In false cases their
gcd is one. In true cases it is $w-T/d$, and some $b_k$ is nonzero
at this root.

Nonzero resultants persist generically. On the native locus a nonzero
first subresultant gives the upper bound one for the gcd degree.
Full degrees avoid losses at infinity. The generating plane supplies
the common root, and the nonzero $b_k$ determines $y$. Thus necessary
conditions suffice. The second calculation interpolates the three
minors from seven values and checks their common gcd.

For native comparisons we use \eqref{witness} with $h=6$ throughout.
For an alternative at start $i$ we use \eqref{prescribe} there and
transform the resulting plane to the other chart. We test one mate
in each direction for sources, and one with the actual ordered
marks for a mixed observation.

\newpage
\subsection{The four-space and the exceptional direction}\label{fivecase}
At directed shift five the other flag starts at current position 6.
Its positions $1,6,7,8$ become $6,3,4,5$. Recall
$E_*=\langle Z_3,Z_4,Z_5,Z_6\rangle$ from Lemma~\ref{hidden}.
At a generic plane,
\begin{equation}\label{forget}
 Y\cap E_*=\langle B_*+wZ_6,\ D_*+I(w)Z_3\rangle .
\end{equation}
Indeed the first row of \eqref{surf} lies outside $E_*$.
Use coordinates $[a,b,c,d]$ in the basis $(B_*,Z_6,D_*,Z_3)$
of $E_*$. Its determinant completed by $Z_1$ is nonzero in our tests.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Second input & $P_*$ & $R_*$\\\midrule
Source tuple & $B'_*$ & $a'_*$\\
Wall marks & $Z_6+d' Z_4$ & $Z_6+e' Z_4+f' Z_5$\\\bottomrule
\end{tabular}
\end{center}
In both rows $P_*$ plus a multiple of $Z_3$ lies in $Y$, as does
$R_*$ plus a multiple of $Z_6$. Hence
\begin{equation}\label{exception}
 w=\frac{b(P_*)}{a(P_*)},\qquad d(R_*)=I(w)c(R_*) .
\end{equation}
All denominators are nonzero in the tests. Every false case violates
the second identity. In native two-source cases $p(D'_*,Z'_3)=0$
has a nonzero coefficient of $y$, giving the plane.

The exclusion of planes contained in $E_*$ matters. For example
applying \eqref{sextics} at the mate sample $i=0,j=5$ leaves a
spurious cubic for each type of second observation. At $y=-7/5$
the whole plane lies in $E_*$. A conjugate of the generic plane
still has a two-dimensional intersection, so it must pass
\eqref{exception}.

For the wall input both $W_j=R_*$ and $V_j=P_*+T_jZ_3$
are recovered from \eqref{forget} by intersecting with the fixed
external triples. Thus the projected data for the correct choice
recover five parameters. The remaining family is
\begin{equation}\label{fourpencil}
 Y(y)=\langle W_j,V_j,a_*+yZ_1\rangle .
\end{equation}
Varying $y$ preserves both the source profile and the three wall marks.
The scale $A_j$ in \eqref{scale} is a rational function $g(y)/k(y)$ of
degree at most four, since $T_j$ is fixed. Thus reinstating the scale
has a different effect from the ordinary placements.

\lead{Degree and branching.}
For all eight starts the degrees of $g,k$ are four, the two polynomials
are coprime and the binary discriminant
\[
 \operatorname{disc}_y\!\left(g(y)-z k(y)\right)
\]
is squarefree of degree six in $z$ at the rational witness in
\eqref{witness} with $h=6$. Also $g$ has a double zero at $y=0$ with $k(0)\ne0$.
These are open conditions with the indicated double factor forced by
$p_{23}^2$ in the wall chart. Indeed at $y=0$ the last vector of
\eqref{fourpencil} belongs to the span of wall positions 2 and 3.

\newpage
\subsection{The four sheets are genuine}
There are six simple branch values and no hidden branching at infinity.
A simple discriminant zero gives a single double point of the binary
quartic fiber. Over the algebraic closure of the five-parameter base this
is a connected degree-four map from a projective line. Over the complex
numbers the small loops around the branch values generate its monodromy
and act by transpositions. A transitive group generated by transpositions
is symmetric, since the graph of the transpositions is connected.
This gives geometric group $S_4$. The four points correspond to distinct
planes, as the plane recovers $y=1/f_i$.

\lead{Genus of the Galois closure.}
For fixed general values of the five recovered parameters the smooth
Galois closure has degree 24 and six branch values of inertia two.
Riemann--Hurwitz gives $2g-2=24(-2+6/2)=24$, hence $g=13$.
The sign quotient is a double cover of genus two. The three partitions
into two pairs give a degree-three resolvent of genus one, since every
transposition exchanges two partitions and fixes the third.

\lead{Four real preimages.}
At the common witness take $i=0,j=5$. The output scale on the pencil is
\[
 A_5(y)=\frac{1285625\,y^2(5y+16)(275y+64)}
 {8(45y+8)(6428125y^3+28864400y^2+2949120y+262144)} .
\]
For $A_5=21175/56968$ the cleared equation, up to scale, is
\[
 (5y-1)(53411875y^3+131494000y^2+40140800y+1835008)=0 .
\]
The cubic changes sign on $(-3,-2)$, $(-3/10,-1/4)$ and
$(-3/50,-1/20)$. The original rational point is $y=1/5$.
In fact the source chart along the pencil is
\[
 \left(\frac{68}{35y+27},\frac{204}{35y+27},\frac{-17}{5y+16},
 \frac{-51}{5y+16},\frac{4}{5y},\frac1y\right).
\]
At $\tau=d(y)t$ its quintic is the one at $y=1/5$ in the same $t$
coordinate multiplied by $2(5y+16)/(25y+29)$. All four roots avoid
the chart and measurement degeneracies by polynomial gcd. Thus the
four real planes have identical observations.

\smallskip
\noindent\makebox[\linewidth]{\includegraphics[width=.94\linewidth]{quartic.pdf}}
\notefig{8}{Two intervals of the same rational function. The horizontal
line is the observed scale. The dashed vertical line on the right is the
pole $y=-8/45$. Four real preimages of the scale do not imply four
simultaneously positive physical charts.}

\newpage
\section{From the incidence tests to the inverse}\label{rigid}
For specified starts, the following are the complete incidence
counts. The middle column lists the number of geometric assignments
in the direct enumeration. It is included to explain the reduction.
The proof here uses the last two columns.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Observations & Assignments & Native tuples, all orders & One mate\\\midrule
Two sources & 100,800 & 28 & 56\\
Ordinary mixed & 17,280 & 288 & 48\\
Offset five & 2,880 & 48 & 8\\
Same start & 2,880 & 48 & by $u$\\\midrule
Total & 123,840 & 412 & 112\\\bottomrule
\end{tabular}
\end{center}
For each native source pair the sole surviving plane is the generating
one. The 28 tests split into 20 by \eqref{sextics} and eight by
\eqref{exception}. Of the 56 directed mate tests for two sources,
40 and sixteen use these tests respectively. All fail. For the
mixed tests the corresponding counts are 48 and eight. All fail
as well. Section~\ref{rank} and Lemma~\ref{indep} now put the native
tuples in the observation field, even with mark orders hidden.

In every mixed list the native tuple accepts precisely the true
mark order. Ordinary placements determine $w,y$. At offset five
only $w$ is determined before the scale, with the four solutions
above after restoring it. At the same start the order test is
$e'/f'=u,\ 1/d'=x_0+x_1/f'$. This sets $y$ and $q$, hence
$F=q\gamma/E_\infty$. The scale is already fixed and $w$ is free.

\lead{Unknown placements.}
If two image closures of the same kind agree, pulling the rational
tuple inverses back to a generic plane gives a rational comparison
over each source profile. By Corollary~\ref{transfer} its start is
unchanged or transferred between 0 and 7. At \eqref{witness} with
$h=6$ the resulting tests give
\begin{center}\small
\begin{tabular}{@{}lrrl@{}}
\toprule
Kind & True & False & Test\\\midrule
Two sources & 28 & 13 & \eqref{sextics} or \eqref{exception}\\
Ordinary mixed & 48 & 2,112 & \eqref{sextics}\\
Offset five & 8 & 52 & \eqref{exception}\\
Same start & 8 & 52 & Two mark equations\\\bottomrule
\end{tabular}
\end{center}
Of the 2,229 false cases, $64\cdot5=320$ are incorrect orders at
the native placement, already counted above. The remaining 1,909
compare different placements.
Among ordinary placements twelve have two possible receiving source
starts, the rest one. Thus there are $(48+12)6\cdot6=2160$
comparisons in that row. For source pairs twelve changes of one end
and one exchange of both are possible. For an unordered input the
inverse image under the swap quotient is the union of the two ordered
images, so the same tests suffice.

\newpage
\lead{Separating the observation classes.}
For ordinary, exceptional and same-start mixed observations the
full image dimensions are six, six and five respectively. Dropping
the scale gives six, five and five. Thus the full closures are
distinguished. With only marks we compare within each specified
class. Source and wall profile types were distinguished in
Section~\ref{sourceparse}. This proves Theorems~\ref{main}
and~\ref{mixedthm} for consecutive rows.

\section{Changing the external frame}\label{frames}
\begin{theorem}\label{variable}
Theorems~\ref{main} and~\ref{mixedthm} hold for a general known
ordered frame of eight rows in dimension five, including a relatively
open dense subset of the strictly positive frames.
\end{theorem}
\begin{proof}
The chart recurrences, affine equations, four-space lemma and
degree bounds use the given rows as variables. The rational mate
sample \eqref{prescribe} does too. Nonvanishing of all denominators,
required determinants, subresultants and discriminants at the given
witnesses persists on an open set of frames. This covers the wall
tests as well as the quartic branching. In the comparison of placements
even the tie of 0 and 7 disappears on a general frame by
Section~\ref{descent}. The remaining tests with unchanged source
start already occur in the table.

We also need Lemma~\ref{indep} on each fixed general frame. For
every nonempty product of the eight discriminants clear denominators
in the six chart variables without cancelling under specialization.
Write the result as $a/b$. A square rational function requires $ab$
to be a square polynomial up to scalar over the algebraically closed
coefficient field. Choose an even bound $2D$ for its total degree
across frames. In the projective space of polynomials of degree at
most $2D$ the square locus is closed, being the image of projective
space of polynomials of degree at most $D$ under squaring. This
includes drops of degree. At the original frame $ab$ is nonzero
and outside this locus by the two evaluations in the lemma. Exclude
the inverse images of these closed sets for all 255 products and
the zero polynomials. This proves the claim.
\end{proof}

All statements use the given row representatives. The proof does
not infer the frame from the observations. The single-profile group
and the next real theorem apply on every strictly positive frame.
The two-observation inverse may have special degeneracies there.

\medskip
\noindent\includegraphics[width=\linewidth]{translation.pdf}
\notefig{9}{A different coincidence affects wall measurements.
For the two placements starting at 3 in Section~\ref{deletions},
the first scale uses seven abscissae. Shifting the start by one
translates them all by one. Changing the last abscissa from 8 to 9
breaks that translation.}

\newpage
\section{The positive real domain}\label{real}
This section works for any eight real external rows with all increasing
five-row minors positive. Cyclic shifts preserve that sign in rank five.
Write $\mathcal U_i$ for the image of \eqref{chart} with
$q,h,r=-T,k=-d,e,f$ all positive. Take the full chart before removing
any special loci for the measurements.

\begin{theorem}\label{atlas}
The $\mathcal U_i$ are open six-cells. Only neighbors meet, each such
overlap is an open six-cell, and there are no triple intersections.
The union has the homotopy type of a circle.
\end{theorem}

\lead{The missing columns.}
Orient $p_{ab}=-\det(U,V,W,Z_a,Z_b)$. The only nonzero ordered
maximal minors of the coefficient matrix in \eqref{chart} are negative.
Their negatives are
\begin{center}\small
\begin{tabular}{@{}ll@{\qquad}ll@{}}
\toprule
Triples&Values&Triples&Values\\\midrule
$126,127,128$&$qr,q(e+k),qf$&$136,137,138$&$hr,h(e+k),hf$\\
$167,168,178$&$re,rf,kf$&$267,268,278$&$qre,qrf,qkf$\\
$367,368,378$&$hre,hrf,hkf$&&\\\bottomrule
\end{tabular}
\end{center}
\noindent Expansion gives strictly positive consecutive brackets, including
$p_{81}$, since a triple avoiding the given pair always occurs.
Also $p_{35},p_{46}>0$ because the only intervening columns, 4 and 5,
are missing. The inverse is
\[
 (q,h,r,k,e,f)=
 \left(-\frac{p_{13}}{p_{23}},\frac{p_{12}}{p_{23}},
 \frac{p_{17}}{p_{67}},-\frac{p_{16}}{p_{67}},
 \frac{p_{81}}{p_{78}},\frac{p_{17}}{p_{78}}\right).
\]
Conversely positive ratios on this oriented open imply membership.
They solve all three relations, and the expansion proves independence.
Each chart requires negative two-step brackets starting at positions
1 and 7. Shifts by 2, 3 and 4 contradict $p_{35}>0$, $p_{46}>0$ and
$p_{35}>0$ respectively. Reversal excludes 5 and 6.

\lead{The next chart.}
The remaining tests there are $p_{24},p_{27}<0$, since
$fp_{28}=p_{12}-e p_{27}$. Put $B_{abc}=[abc]$ as in Section~\ref{setup}.
Expansion gives $p_{2j}=-B_{12j}+hB_{23j}$ and
$B_{123},B_{124},B_{234}<0<B_{127}$. Thus with $x=1/h$ the interval is
\[
 \max(0,L_*)<x<H_*,\qquad L_*=\frac{B_{237}}{B_{127}},
 \qquad H_*=\frac{B_{234}}{B_{124}}>0 .
\]
The Pl\"ucker relation modulo $V,W$ with row 2 fixed gives
\[
 (H_*-L_*)B_{124}B_{127}=-B_{123} B_{247},\qquad
 B_{247}=-f[12478]+r[12467]+rf[24678].
\]
Hence one chooses $q,k,e,f$ freely positive, then
$0<r<f[12478]/([12467]+f[24678])$, then $x$ in the displayed interval.
This is an open six-cell. The nerve of this good cover is the
eight-cycle, proving Theorem~\ref{atlas}.

\newpage
\subsection{Winding with regular marked evaluations}
Normalize the brackets by one positive global consecutive bracket.
With indices inside each shift and $b_+=\max(b,0)$ put
\[
 a_i=(-p_{13})_+(-p_{16})_+(p_{17})_+,\qquad
 z_*=\sum_{i=0}^7 a_i\exp(2\pi\st i/8),\qquad
 \rho=z_*/|z_*| .
\]
The supports are a vertex or an edge of the octagon, so $z_*\ne0$.
Join successive overlap points inside each intervening chart. There
$\arg\rho$ lifts within one step of that vertex angle. Consecutive
lifts agree on the intervening edge and gain $2\pi$ after eight steps.
This loop is a generator.

One can require regularity of the ordered marked evaluations along
each segment. Take $K_*$ to be the maximum over all shifts of
\[
 \frac{[12567]+[12568]}{[12578]},\quad
 \frac{[13567]+[13568]}{[13578]},\qquad
 \eta_*=\frac1{100(1+K_*)}.
\]
Use the logarithmically convex domains $0<e<f<1$, $0<k<1/4$,
$0<r<\eta_* ke$, $q,h>0$. The determinant table gives $0<A<1$,
$R>L>0$, $L/G\le K_*$ and hence $0<M<e/100$. For $a=-k,e,f$
and $v=-k,e,f,r,0,1$ the two terms of
\[
 M(1-A)a(1+a+v+Aav)-(1+a)^2(1+v)^2
\]
have magnitudes at most $4M$ and at least $(3/4)^4$ respectively,
also after exchange. The quadratic leading coefficients are nonzero
by the same bounds. The discriminants in the two orders are
\[
 Ma^2(1-A)^2\{M(1+Aa)^2+4(1+a)^2\},\qquad
 M(1-A)^2(M-4a)(1+a)^2 .
\]
Thus each has simple finite nonzero roots avoiding the fixed atoms.

To meet the next domain take $k=\epsilon,e=\epsilon^2,r=\epsilon^5$,
$f=1/2,h=1$ and choose $q$ so $p_{81}=2p_{28}$. Indeed
\begin{align*}
 p_{81}&=re(q[12678]+h[13678]),\\
 p_{28}&=h(r[12368]+(e+k)[12378])+re([12678]-h[23678]),\\
 p_{12}&=h(re[12367]+rf[12368]+kf[12378]).
\end{align*}
For small positive $\epsilon$ this gives $q>0$ and $p_{24}\to-f[12348]$.
In the next chart $f'=1/2$, $e'/f'=p_{12}/p_{28}=f/(1+\epsilon)
+O(\epsilon^4)$, $k'=ff'-e'\sim\epsilon/4$ and $r'=ef'$. All required
inequalities follow. Join the overlap points by straight segments in
logarithms. This construction concerns individual marked evaluations.
It need not avoid all coincidences among different channels.

The fourth roots of $\rho$ and of $\rho^{-1}$ realize holonomies
$+\st$ and $-\st$ on this generator. A rank-one local system can have
any nonzero complex holonomy here. The topology selects neither the
order nor the sign, and gives no identification with the phase of the
signed differential.

\newpage
\section{How many measurements are needed?}\label{fewer}
The results here apply both to the consecutive moment frame and to
a general known frame. We count over an algebraically closed field
of characteristic zero and restrict to the regular open throughout.

\subsection{Two of the three marks}

Give the source profile at $i$ and two named numerical marks at $j$.
Give both shifts as well. One can compute the exact degrees in
Corollary~\ref{minimum}. The table gives the degrees \emph{per tuple}.
Multiply each finite entry by sixty for the observed profile. The
symbol $\infty$ denotes a positive-dimensional fiber. The second column
lists the marks that vary with $y$ at fixed $w$ in \eqref{surf}.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$j-i$ & Vary with $y$ & $d_j,e_j$ & $d_j,f_j$ & $e_j,f_j$\\\midrule
1 & $d,f$ & 3 & 6 & 3\\
2 & $d,e$ & 3 & 2 & 2\\
3 & $e,f$ & 2 & 2 & 3\\
4 & $d$ & 3 & 1 & $\infty$\\
5 & none & $\infty$ & $\infty$ & $\infty$\\
6 & $d,e,f$ & 5 & 6 & 3\\
7 & $d,e,f$ & 4 & 3 & 1\\\bottomrule
\end{tabular}
\end{center}
For example, $e_{i-1},f_{i-1}$ give exactly one point in each family.
At the next shift $d_{i+1},f_{i+1}$ give six in each.

\lead{Elimination.}
Write $P=(n+\nu w)^2$, $J_*=\gamma(l+\delta w)(nH+\nu w)$, so
$I=J_*/P$. In local source labels the brackets
\[
 p_{rt}=\det(a_*+yZ_1,\ B_*+wZ_6,\ P D_*+J_*Z_3,\ Z_r,\ Z_t)
\]
are affine in $y$ and at most cubic in $w$. Let $a,b,c,d$ denote
the four positions ending at the start of flag $j$. Then
\[
 d_j=p_{da}/p_{ab},\qquad e_j=p_{cd}/p_{bc},\qquad f_j=p_{db}/p_{bc}.
\]
Any mark moving in $y$ gives a projectivity over the field in $w$.
If only one moves, the degree in $w$ of the other counts the solutions.
If neither moves, $y$ is free. For two moving ratios $r=N/D$, $s=U/V$
form the determinant of the coefficient vectors in $(1,y)$,
\[
 \det(N-rD,\ U-sV).
\]
Divide its four coefficients in $1,r,s,rs$ by their polynomial gcd in
$w$. Over the field in $w$ this is the graph of a projectivity between
the readings. It is irreducible, hence remains irreducible after making
the coefficients primitive. Positive degree in $w$ gives dominance
and counts the solutions, since $y$ is recovered rationally.
The distinction between one and two moving marks matters. Clearing
both equations in the first case can include spurious roots at a
base point of the pencil.

\newpage
\subsection{Cancellations in the degree table}

Use the basis $(Z_1,B_*,Z_6,D_*,Z_3)$. Quotient by the middle two
rows in the determinant via
\[
 (\xi_1,\xi_B,\xi_6,\xi_D,\xi_3)
 \longmapsto (\xi_1,\xi_6-w\xi_B,P\xi_3-J_*\xi_D).
\]
All three-row brackets here agree with the five-row brackets up to a
common factor. Write $(z,A',B')$ for the first row, with $z$ a translate
of $y$. The degrees of $A',B'$ in $w$ are at most one and two.
By Lemma~\ref{hidden} and \eqref{surf} the eight rows become
\[
\begin{array}{c|ccc@{\qquad}c|ccc}
 1&1&0&0& 5&0&r_5&s_5\\
 2&h_2&k_2 A'&k_2 B'-J_*& 6&0&1&0\\
 3&0&0&P& 7&h_7&k_7 A'-w&k_7 B'\\
 4&0&r_4&s_4& 8&h_8&k_8 A'+uw&k_8 B'
\end{array}
\]
with constants $h_m,k_m$ and polynomials $r_m,s_m$ of degrees at most
one and two. A bracket with 1 is independent of $z$. A bracket of two
rows in positions 3 through 6 is proportional to $z$.

When $e,f$ both move, the last two components of $Z_d+eZ_b+fZ_c$
must be proportional to $(A',B')$. This gives an affine equation in
$e,f$ of degree at most three in $w$. It is nonzero by the displayed
rows. The remaining upper bounds follow as below.
\begin{enumerate}[label=\textcolor{teal}{\arabic*.}]
\item $e$ is fixed in $z$ of degree at most three in $w$. The moving
pair has the general bound six.
\item $f=1/I$. For $d,e$ the positions are $8,1,2,3$. Both denominators
use 1. Both numerators contain $P$, and $p_{23},p_{12}$ both contain
$A'$. The determinant coefficients thus share $A'P$, leaving degree
at most three.
\item Expanding $U$ gives $d_j=p_{41}/p_{12}=(D/I+N)/[123]$ in
the original determinants. Dividing $D,N,[123]$ by $d_i f_i$ gives
$l+\delta w,n+\nu w$ and an affine polynomial. The first factor
cancels from $D/I$, giving degree at most two.
\item $e,f$ are fixed in $z$ with degrees at most three and one, since
$f=p_{53}/p_{34}$ cancels $zP$.
\item All four positions are in the hidden four-space.
\item $e=p_{67}/p_{56}$ uses two brackets of degree at most two.
Thus $d,e$ give at most five and $d,f$ at most six.
\item Brackets among $6,7,8$ share $B'$. After division $e,f$ have
degrees at most one and zero in $w$ at fixed $z$. For their joint
condition the three coefficients share $B'$ and reduce to linear
polynomials.
\end{enumerate}

\lead{Attainment.}
For each shift at $(u,H,\lambda_R,\gamma)=(2,3,4,5)$, solving
\eqref{affine} and taking the bracket gcds gives exactly the table.
Degree after cancellation cannot increase under regular specialization.
Indeed homogenize the coefficient list to degree six, or three for
one ratio. A common divisor of specified homogeneous degree is a
closed condition by projective multiplication, including at infinity.
The script \texttt{observations.py} implements this test directly with
the five-row brackets. The specializations are in the consecutive frame
and also at the changed last abscissa of Section~\ref{frames}.

\newpage
\subsection{Which part of a wall observation was lost?}\label{deletions}

\lead{Discarding one scale after calibration.}
Take two unordered triples of numerical marks with the two sets
distinguished. For non-neighbors the 1,440 choices of shifts and
orders give distinct planes. Compare the normalized brackets in one
five-row basis at the specialization of Section~\ref{walljoin}.
For a general frame the scale of the first triple suffices to decide
among them. At abscissae $(1,2,3,4,5,6,7,9)$ all 1,440 first scales
are distinct.

In the consecutive frame the first scale gives 1,296 singletons and
72 doublets. The only ties are
\[
 (3,5)\longleftrightarrow(4,6),\qquad(3,6)\longleftrightarrow(4,7)
\]
with the same two mark orders. These hold identically. In each case
the plane intersection and first scale use only local positions
$1,2,3,4,6,7,8$ at the first shift. Their abscissae $4,5,6,7,1,2,3$
all increase by one. Translation acts by the same invertible linear
map on the seven rows, preserving the scale. The second scale
separates them. For neighbors the sixteen pencils give six points
each if only the earlier scale is supplied and four each for the
later scale, counting placements and orders.

\lead{Deleting endpoints before calibration.}
Retain just the six poles on each uncalibrated line. Even with
individual pole names, \emph{every} pair of distinct shifts maps
dominantly to $M_{0,6}^2$. Thus a general pair of unordered six-pole
configurations admits all 28 placements.

For the differential test take the images of the first five external
rows in the quotient by $Y$ to be $(1,0),(0,1),(2,3),(5,7),(11,13)$.
The last six entries are free. Extrapolate the two quartic polynomials
to the remaining rows. In the order
$\alpha_d,\beta_d,\alpha_e,\beta_e,\alpha_f,\beta_f$ send the first
three to $0,1,\infty$. For the six remaining coordinates across both
flags, all 28 Jacobian determinants are nonzero modulo $p=1000003$.
The supplement \texttt{observations.py} computes each derivative by
a step $p$ modulo $p^2$ with unit denominators, followed by division
by $p$. Full rank gives dominance in characteristic zero. Intersect
the finitely many dense opens and then forget the labels.

\lead{Calibration versus deletion.}
Giving a triple of numbers on the native line, retaining the six
poles up to projectivity, and giving the full eight-point profile are
three different experiments. The last can be converted to the first
two. Without the two endpoints, even naming the poles cannot replace
the missing calibration in this two-line experiment. A separate manuscript \cite{seven} treats the intermediate
experiment of deleting any one point on each line, even when the
instrument types are hidden. Its restoration argument uses the
intact reconstruction proved here.

\lead{Transport.}
The inverse recovers the common plane and hence each measurement law.
Identification of individual sheets along paths requires additional
transition data. The positive loop of Section~\ref{real} gives a test
of that choice. The quartic permutations never occur on simultaneous
strict positive overlaps of the source and exceptional wall chart,
since the shifts differ by five. Thus the group $S_4$ supplies no
phase for this loop.

\newpage
\section{Exact arithmetic and scope of verification}\label{audit}
The accompanying directory contains a guide and a clean replay.
Run \texttt{python -B reproduce.py} with assertions enabled, SymPy
and python-flint. The command checks digests, makes a fresh copy
and performs the following tests. Optional export retains the copy.
The mathematical arguments for irreducibility, genericity and
descent remain necessary.

\lead{Direct wall tests.}
\texttt{walls.py} fits the three pairs in Lemma~\ref{calib} and tries
the critical pair test on the same eight points. It takes determinants
of moment rows on the sixteen neighboring pencils and computes the 256
polynomial gcds. On \eqref{fourpencil} it reconstructs all eight
quartics from \eqref{witness} with $h=6$. It interpolates the binary
discriminant in the scale from seven values, using the degree bound
six and an eighth check. \texttt{four\_real.py} checks the rational
example directly. \texttt{observations.py} handles the non-neighbor
wall tests, degree table and Jacobians.

\lead{One profile.}
In \texttt{group/}, \texttt{check.py} verifies the 28 resultants
of Section~\ref{pairproof}, intermediate identities and the block
calculation for the abstract group. \texttt{endpoint.py} expands
the six original scaled determinants in a general row basis.
In particular the factor $a_3$ uses $u[23467]+[23468]$.
The script \texttt{example.py} constructs both bases of the pencil in
\eqref{forms} with $t_i=4,15,24,-40,-3$. It also takes the discriminants
of the cubics in $u$ on two frames, checking that the shared factors
are accounted for. These examples illustrate the general group argument.

\lead{Two observations.}
In \texttt{incidence/}, \texttt{check.py} uses Vandermonde minors,
linear solves and the two sextics. It tests the 255 rational
nonsquares by integer square roots. A separate implementation,
\texttt{direct.py}, uses only the Python standard library. It
reconstructs the affine equations from physical determinants,
forms the residual quadratic in $u$, checks the character matrix and
interpolates the cut minors. The prescribed mate comparisons are
verified on the original quintics, including a change of coordinate.
Both routes perform the placement tests.

The control script \texttt{compare.py} compares the two sets of
quadratics up to squares and the plane surfaces at 24 samples. It
reintroduces a truncated endpoint coefficient, drops a necessary
incidence equation and checks the spurious cubic at offset five.
The two programs are distinct implementations from the same project.
Their agreement tests the arithmetic and cannot by itself establish
the field arguments.

\lead{Earlier computation.}
The first draft uses finite splitting fields to visit all 123,840
geometric assignments at specified starts. Its archive remains a
separate verification of that enumeration. The present argument
requires none of those rank tables and makes no new assertions
about their individual matrix entries.

\newpage
\section*{Three different loops}
The same word, monodromy, appears in three places in this problem.
The spaces along which one moves distinguish them.

\begin{center}\small
\begin{tabular}{@{}p{.295\linewidth}p{.34\linewidth}p{.275\linewidth}@{}}
\toprule
Move & What is followed & Result\\\midrule
One complex profile & Its possible tuples & $S_3^{20}\rtimes D_5^*$\\[3pt]
One exceptional scale & Four possible planes & $S_4$\\[3pt]
One positive plane & Its chart on the nerve & Winding in $\mathbb Z$\\\bottomrule
\end{tabular}
\end{center}

The first group is large enough to simplify the inverse problem.
Any ambiguity must include two specific alternatives. Their fields
are incompatible at different starts. The second group describes a
genuine fourfold loss of information even after the source tuple and
wall order are recovered. The last loop has no such ambiguity of
algebraic recovery at adjacent starts. It concerns a comparison that
has yet to be specified by the observer.

The results concern the marked laws defined by \eqref{measurement}
and \eqref{walls}. They neither force those choices from a canonical
form nor derive a physical transport of the signed differential.

\lead{Beyond general frames.}
The companion \cite{uniform} treats each strictly positive frame.
Its pages 51--53 separate the mate fields geometrically. For a
fixed finite list of possible frames an ordered pair at distinct
starts still determines the directed gap on a general plane.
A cyclic symmetry can hide the absolute names. Recovering a
continuously unknown frame requires another experiment, as in
\cite{thirteen,wallsampling}. Those conclusions are separate
from the proofs here.
\begingroup\renewcommand{\baselinestretch}{1.0}\footnotesize
\par\smallskip\noindent\lab{A note on process}\enspace 
Learned Response Labs is a research collaboration between the author and AI systems. The author chose the problems and directed the research and review. OpenAI Codex generated much of the mathematics, prose and software. A separate Codex session and Anthropic Claude Code checked the transfer argument and exceptional pencils. The calculations use SymPy and python-flint. ReportLab and pdfLaTeX produce the figures and paper. The author decides whether to circulate the work. This paper is a proof candidate pending external mathematical review.
\par\endgroup

\begingroup\footnotesize
\begin{thebibliography}{10}
\setlength{\itemsep}{1pt}
\bibitem{alr} C. Am\'endola, J. Lindberg and J. I. Rodriguez,
\emph{Solving parameterized polynomial systems with decomposable
projections}, \href{https://arxiv.org/abs/1612.08807}{arXiv:1612.08807}.
\bibitem{face} A. Guetz, \emph{From an eight-point physical residue to the
signed worldsheet trace}, manuscript, 2026.
\bibitem{signed} A. Guetz, \emph{A worldsheet for the signed half of $m=4$
--- the twisted trace $-iH_{24}$ and a fixture $Z_*$ period pairing},
manuscript, 2026.
\bibitem{seven} A. Guetz, \emph{Two sevens. Recovering critical points
and signed walls in the Mullet Transform}, manuscript, 2026.
\bibitem{ms} A. Morgan and A. N. Skorobogatov, \emph{Hasse principle
for intersections of two quadrics via Kummer surfaces},
\href{https://arxiv.org/abs/2407.16459}{arXiv:2407.16459}.
\bibitem{purbhoo} K. Purbhoo, \emph{Jeu de taquin and a monodromy problem
for Wronskians of polynomials}, \href{https://arxiv.org/abs/0902.1321}{arXiv:0902.1321}.
\bibitem{scherbak} I. Scherbak, \emph{Rational functions with prescribed
critical points}, \href{https://arxiv.org/abs/math/0205168}{arXiv:math/0205168}.
\bibitem{uniform} A. Guetz, \emph{The Mullet Transform on Every Positive Frame},
manuscript, 2026.
\bibitem{thirteen} A. Guetz, \emph{Thirteen Pairs}, manuscript, 2026.
\bibitem{wallsampling} A. Guetz, \emph{Locating Two Walls}, manuscript, 2026.
\end{thebibliography}
\endgroup
\end{document}